\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=25mm,left=26mm,right=26mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,enumitem,booktabs,xcolor,fancyhdr,needspace,hyperref,bookmark}
\usepackage{etoolbox}
\newcommand{\step}[1]{\par\Needspace{3\baselineskip}\smallskip\noindent{\bfseries #1.}\enspace\ignorespaces}
\newcommand{\sinc}{\operatorname{sinc}}

\BeforeBeginEnvironment{main}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{prop}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{lem}{\Needspace{4\baselineskip}}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\definecolor{ink}{HTML}{142E42}
\definecolor{accent}{HTML}{00665F}
\definecolor{quiet}{HTML}{536774}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered=true,
pdftitle={Sixth-order tests for lattice mimics of the sine process at Nyquist bandwidth},pdfauthor={Cheolmin Kim},
pdfsubject={Sixth-order tests for lattice mimics of the sine process at Nyquist bandwidth, version 1.0.1. Finite-order determination of admissible lattice spacings},
pdfkeywords={sine process, factorial moments, lattice sampling, determinantal processes, ergodic averages}}
\fancypagestyle{start}{\fancyhf{}
\lfoot{}
\rfoot{\small\sffamily\bfseries\thepage}}
\setlist{leftmargin=1.9em,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3ex plus -.6ex minus -.3ex}{1.2ex plus .1ex}{\color{ink}\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.4ex plus -.4ex minus -.2ex}{.85ex plus .1ex}{\color{ink}\normalsize\bfseries}}
\makeatother
\pretocmd{\subsection}{\Needspace{7\baselineskip}}{}{}
\newtheoremstyle{major}{9pt}{7pt}{\itshape}{}{\color{accent}\bfseries}{.}{.55em}{}
\theoremstyle{major}
\newtheorem{main}{Theorem}

\theoremstyle{plain}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}

\BeforeBeginEnvironment{localtheorem}{\Needspace{7\baselineskip}}
\BeforeBeginEnvironment{cor}{\Needspace{5\baselineskip}}

\DeclareMathOperator{\Rea}{Re}
\newcommand{\E}{\mathbb E}
\newcommand{\Ea}{\mathbb E_a}
\newcommand{\PP}{\mathbb P}
\newcommand{\Pa}{P_a}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\cD}{\mathcal D}

\newcommand{\eps}{\varepsilon}
\newcommand{\orderstat}[1]{X^{[#1]}}
\newcommand{\av}{\mathcal A_M}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\tup}{\boldsymbol z}
\newcommand{\hz}{\widehat}
\begin{document}
\thispagestyle{start}
\noindent{\sffamily\small\color{accent}\bfseries PROBABILITY\enspace / \enspace POINT PROCESSES
\hfill VERSION 1.0.1\enspace / \enspace 2 JANUARY 2027}\par
\vspace{7pt}
\noindent{\color{ink}\fontsize{21}{24}\selectfont\bfseries
Sixth-order tests for lattice mimics of the\\
sine process at Nyquist bandwidth\par}
\vspace{7pt}
\noindent{\large Cheolmin Kim}\hspace{1em}{\small\color{quiet}Independent researcher, Republic of Korea}\hfill{\small\href{https://orcid.org/0009-0003-0141-5777}{ORCID 0009-0003-0141-5777}}\par
\vspace{9pt}
\hrule height .45pt
\vspace{7pt}
\begingroup\small
\noindent\textbf{Abstract.}
Which lattices can reproduce the band-limited factorial correlations of the sine process of intensity one? We allow arbitrary multiplicities and a common offset that may depend on all the counts. At Nyquist bandwidth \(1/(2a)\), agreement at order six alone gives exactly the all-order range of spacings \(0<a\le1/2\). A unit frequency shift folds two shared-label terms back into the band, leaving a three-label average to square. A separate argument recovers all lower orders from any single order for the same law.

At every admissible spacing some laws agree through six and fail at seven. For the same spacings and \(r\ge2\), the sharp order for mean-square convergence of integer translation averages is \(2r\) whenever the symmetrized Fourier transform of the \(r\)-point test is nonzero at an integer total frequency. The least order deciding the spacing remains between four and six.\par
\endgroup
\vspace{7pt}
\hrule height .45pt

\section{Which spacings admit a match?}\label{intro}

Paper~I \cite[Theorem A]{Kim} determined which spacings admit a lattice process agreeing with the sine process at every order. Can one order certify the same range? For a given law two further questions arise. Must the next correlation agree? Must translation averages approach the sine mean?

Take a sine process of intensity one, lattice spacing \(a>0\) and bandwidth \(B=1/(2a)\). Dividing positions by \(a\) gives a unit grid and target intensity \(a\). Put
\[
 I=(-1/2,1/2),\qquad \ee(t)=\exp(2\pi i t),\qquad
 K_a(x)=\int_{-a/2}^{a/2}\ee(tx)\dd t .
\]
Consider a random counting measure
\begin{equation}\label{grid}
 X=\sum_{j\in\Z} N_j\delta_{j+\Theta},\qquad
 N_j\in\Z_{\ge0},\qquad 0\le\Theta<1 .
\end{equation}
The offset may depend on all the counts. We impose no stationarity or moment conditions in advance.

Let \(\cD_s\) consist of the inverse transforms of \(C_c^\infty(I^s)\), with forward kernel \(\ee(-x\cdot\xi)\). Write \(\orderstat s(f)\) for the sum over ordered tuples of distinct particle labels. Agreement at order \(s\) means that for every \(f\in\cD_s\),
\begin{equation}\label{match}
 \E\orderstat{s}(f)=L_{a,s}(f):=\int_{\R^s} f(x)
          \det[K_a(x_i-x_j)]_{i,j=1}^s\dd x .
\end{equation}
Write \(S_{[m]}\) for the spacings admitting a law satisfying \eqref{match} at \(m\) alone, \(S_m\) for those admitting one law at orders \(1,\ldots,m\), and \(S_\infty\) for those admitting one law at all orders.

\begin{main}[Sixth-order certification]\label{A}
At Nyquist bandwidth,
\begin{equation}\label{spacing}
 S_{[6]}=S_6=S_\infty=(0,1/2].
\end{equation}
For every integer \(m\ge2\), agreement at order \(m\) implies all lower orders for that same law. In particular \(S_{[m]}=S_m\). The least \(k_*\) for which \(S_{k_*}=S_\infty\) satisfies \(4\le k_*\le6\).
\end{main}

\step{Conventions}Distinguish particles even at the same position. If a tuple uses site \(j\) a total of \(k\) times, its multiplicity factor is \((N_j)_k=N_j(N_j-1)\cdots(N_j-k+1)\). For instance two particles at a single site give two ordered pairs. Use the pointwise Fourier inverse. For nonnegative tests the sum is defined in \([0,\infty]\). Agreement on these tests implies \(\E\orderstat s(|f|)<\infty\) for each test by Section~\ref{local}. We allow complex tests and write \(\Ea\) for sine expectation.

\subsection{Why six orders suffice}
The existence of a process with prescribed correlations is a realizability question \cite{KLS,KLS2}. Here each order gives only the part seen inside the open Fourier box. For a specified translate and under uniform local moment bounds, Lagarias and Rodgers \cite[Theorem 1.8(iii)]{LR} obtain a Nyquist obstruction using four orders and a sum of two counts at odd separation. For a common shift depending on the counts, Paper~I gives the all-order criterion \(a(1+B)\le1\) in physical units. At \(B=1/(2a)\) it yields \(S_\infty=(0,1/2]\). Aligning the fourth-order test of Lagarias and Rodgers by the covariance argument of Paper~I \cite[Lemma 2.2]{Kim} uses eight labels. To reach six, we change the statistic before aligning it.

\step{A common phase}At every particle position \(x\) we have \(\ee(x)=\ee(\Theta)\), even with multiplicities. In a product of a pair statistic and a linear statistic, a repeated label therefore permits a unit frequency shift. The term we must average has three distinct labels. Folding the two shared-label terms gives a statistic whose sum-of-squares identity uses the common phase. The sine process has no such constraint. Above the threshold the statistic has negative sine expectation.

\step{One order alone}This argument first uses several orders. To work with six alone, we fill the unused slots of a lower-order statistic with broad probes. A signed probe with zero integral controls the error through a transposition in the sine determinant. Section~\ref{desc} obtains pointwise upper and lower bounds using only the top order and a constant.

\subsection{Separating tests above the threshold}
Agreement at order six requires equality for every sixth-order test. For a fixed \(a>1/2\), can one such test rule out a match? How far can we vary \(a\) while keeping the tests fixed? Part (iii) of \thm{uniform} follows directly from the construction of Lagarias and Rodgers \cite[Theorem 1.8(i)]{LR}.

\begin{main}[Uniform and fixed-spacing separation]\label{uniform}
The following statements hold in unit-grid coordinates.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{ray} For each \(\eta>0\) there are real symmetric tests \(F_s\in\cD_s\), \(1\le s\le6\), independent of \(a\), such that
\[
 Q(C)=\eta^2+\sum_{s=1}^6 C^{[s]}(F_s)\ge0,\qquad
 \Ea Q\le-\eta^2\quad(a\ge1/2+\eta).
\]
Here and below \(C\) is any finite configuration on any common translate of \(\Z\), with arbitrary multiplicities.
\item\label{pure} For each fixed \(a>1/2\) there are a real symmetric \(F\in\cD_6\) and \(\eps>0\) such that
\[
 C^{[6]}(F)\ge L_{a,6}(F)+\eps
 \quad\text{for every such }C.
\]
\item\label{finite} For every fixed finite list of admissible tests, even at arbitrary orders, some spacing \(a>1/2\) admits a law matching the entire list.
\end{enumerate}
\end{main}

\Needspace{8\baselineskip}
The inequalities in \thm{uniform} extend by truncation to infinite configurations on which the indicated sums converge absolutely. In (ii) the empty configuration forces \(L_{a,6}(F)<0\). A finite list of pure tests suffices on any compact subset of \((1/2,\infty)\). On an unbounded set one cannot even choose a separator from a fixed finite list, using one member at a time (Proposition~\ref{purelimit}). The mixed statistic in (i) works on a whole ray.

\subsection{Does a given realization continue?}
At each admissible spacing, \thm{A} guarantees a law that matches at every order. A different law at the same spacing can match through six and fail at seven. This is the case \(r=7\) of the following construction.

For \(0<a\le1/2\) let \(\Pa\) be the binary law on \(\Z\) whose inclusion probabilities on distinct sites are the minors of \(K_a(i-j)\). We recall its construction below. A \emph{uniform suspension} places the counts on the grid with an independent uniform \(\Theta\). All mixing and ergodicity statements concern integer shifts of the counts. Mixing of every finite order means factorization for every fixed finite number of events whose translates become pairwise separated.

\begin{main}[Different laws agreeing on every set of fewer than \(r\) sites]\label{branch}
For \(0<a\le1/2\) and \(r\ge2\), the space of stationary binary count laws contains a continuous injective image \(t\mapsto P_t^*\) of \([-1,1]^{\N}\) in the weak topology, with \(P_0^*=\Pa\). Each law mixes at every finite order and agrees with \(\Pa\) on every set of at most \(r-1\) sites, at arbitrary distances. After uniform suspension the order-\(r\) expectations are affine in \(t\). For two distinct parameters, every nonempty relatively open subset of
\[
 \{\xi\in I^r:\ \xi_1+\cdots+\xi_r=0\}
\]
supports a distinguishing Fourier trace of an order-\(r\) test. A complex test can have Fourier support in any prescribed neighborhood \(W\) of the patch. A real test can use \(W\cup(-W)\), and a real symmetric test can have Fourier support in \(\bigcup_{\pi\in\mathfrak S_r}\pi(W\cup(-W))\).
\end{main}

In the path ensemble of Section~\ref{paths}, selected particles can each occupy either of two neighboring sites. Correlating \(r\) such choices by parity preserves every marginal on fewer than \(r\) sites. Distinct parameters give mutually singular count laws by ergodicity. After uniform suspension, comparing any \(t\ne0\) with \(t=0\) detects the failure at order \(r\). Only the order-\(r\) expectations are asserted to be affine.

\subsection{An exact order for averaging}
Squaring the average of triples in one proof of \thm{A} uses up to six labels. At an admissible spacing, do five orders force convergence in mean square to the sine mean for every three-point test? For \(r\) points we compare \(2r-1\) orders with \(2r\).

Put \(f_n(x)=f(x-n\one)\), with \(\one=(1,\ldots,1)\), and set
\begin{equation}\label{VM}
 A_M(f)=\frac1M\sum_{n=1}^M \orderstat{r}(f_n),\qquad
 V_M(f)=\E|A_M(f)-L_{a,r}(f)|^2 .
\end{equation}
Let \(f_{\rm sym}(x)=(r!)^{-1}\sum_{\pi\in\mathfrak S_r}f(\pi x)\). This replacement preserves both the factorial statistic and its sine mean. A test is \emph{active} if \(\hz{f_{\rm sym}}\) is nonzero somewhere on at least one plane \(\sum_i\xi_i=q\), \(q\in\Z\). Otherwise it is \emph{inactive}. Integer totals arise from averaging by integer translates. For example, a test antisymmetric in two slots has zero factorial statistic even when its unsymmetrized trace is nonzero. At \(r=2\) only total zero is available. At \(r=3\) the additional totals \(1,-1\) are precisely those used by the folding argument and its conjugate.

\Needspace{19\baselineskip}
\begin{main}[Sharp order for mean-square averaging]\label{sharp}
Fix \(r\ge2\) and \(0<a\le1/2\). Activity is always tested after symmetrization.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Agreement through \(2r\) gives \(V_M(f)=O_{a,r,f}(M^{-1})\) uniformly over the matching laws.
\item There is one stationary binary count law agreeing with \(\Pa\) on every set of at most \(2r-1\) sites whose uniform suspension satisfies
\[
 \lim_{M\to\infty}V_M(f)=\inf_{M\ge1} V_M(f)>0\qquad\text{for every active } f\in\cD_r .
\]
\item For any prescribed sequence \(\rho_M>0\) tending to zero, there is a stationary binary count law mixing at every finite order, with the same \(2r-1\) site agreement, whose uniform suspension satisfies for every active \(f\)
\[
 V_M(f)\longrightarrow0,\qquad V_M(f)/\rho_M\longrightarrow\infty .
\]
\item For an inactive test, \(V_M(f)=O(M^{-2})\) under a uniform local \(2r\)-moment bound, with the constant also depending on that bound. No matching is required.
\end{enumerate}
\end{main}

Part (i) follows from the covariance argument in Paper~I \cite[Lemma 2.2]{Kim}. The count law in (ii) must be nonergodic by Section~\ref{slow}. In (iii) we choose one mixing law for each rate, before choosing the test. For triples, six orders are sharp for averaging. The examples in (ii) lie at admissible spacings, so they leave \(k_*\) open.

\subsection{Two ways to treat the offset}
\step{Choosing a representative}The obstruction in Section~\ref{excl} uses the original coupling. A complementary proof changes the coupling first. By \thm{station} (Section~\ref{alternative}), at every spacing feasible through \(m\ge2\) one may take stationary counts and an independent uniform offset. One can retain a stationary count marginal, or retain an initially independent offset law while making the counts stationary. The key is uniform integrability at the highest available order, even for odd \(m\).

For \(a>1/2\), the first four orders then force the mean and variance of one count \(N\) to be \(a\) and \(1/4\). Agreement through six would give
\[
 0=\E[N(N-a-1/2)^2]\ge (a-1/2)^2/(4a)>0 .
\]
To recover a count from the open band we first rule out an alternating component at the missing frequency. Section~\ref{residual} shows what variation with the offset would remain at orders four and five.

\step{Keeping the coupling}What can we infer about the original offset? Suppose \(a>1/2\) and four orders agree. Put \(\zeta=\ee(\Theta)\). By \thm{phase} (Section~\ref{origoff}), for either one-sided tail \(\mathcal T\) of the counts taken separately,
\[
 (4a-1)|\E\zeta|\le \|\E[\zeta\mid\mathcal T]\|_2\le1.
\]
A trivial tail on either side therefore forces the first harmonic to vanish. Squaring the triple from Section~\ref{excl} uses six labels. Section~\ref{origoff} instead tests a weak limit of its averages against bounded functions.

\step{Plan of the proofs}Sections~\ref{positive}--\ref{desc} settle the spacing question and construct separating tests (A and B). Sections~\ref{alternative} and~\ref{origoff} change the coupling and then return to the original law (E and F). Sections~\ref{paths} and~\ref{aver} vary the law at an admissible spacing (C and D). Section~\ref{last} uses the triple from Section~\ref{excl} to explain why the minimum order for spacing remains open.
\clearpage

\section{Sampling and a law that passes three orders}\label{positive}
Sampling gives the positive half of \thm{A}. To see why three orders cannot settle the question, we will compare ordinary and factorial moments. Ordinary products allow the same particle to be chosen twice. At second order their difference is the sum over just that particle, even when distinct particles occupy one site.

\subsection{Sampling on a specified translate}
We recall the sampled construction in the range of \cite[Theorem 1.8(i)]{LR}. The half-spacing case also underlies the construction in \cite[Section 4]{LRAH}. The present question uses the full open product box \(I^s\) at every tested order. Part~(iii) of \thm{uniform} is a direct consequence of this range and compact support inside the open band. For \(0<a<1\), choose odd integers \(m=2h+1<N\) with \(m/N\to a\) and put
\[
 U_{xk}=N^{-1/2}\ee(kx/N),\qquad x\in\Z/N\Z,\quad -h\le k\le h.
\]
Give each \(m\)-element site set \(Y\) probability \(|\det U_Y|^2\), where \(U_Y\) restricts the rows. For diagonal \(Z\), Cauchy--Binet gives the generating function
\[
 \E\prod_{x\in Y}(1+Z_{xx})
 =\det(I+U^*ZU)=\det(I+ZUU^*).
\]
Thus inclusion probabilities are principal minors of \(UU^*\). On each fixed finite set of integer sites the entries tend to \(K_a(i-j)\). Inclusion--exclusion and consistency give the infinite binary law \(\Pa\). Its count shift is stationary.

For a test of coordinate frequency radius at most \(\beta\), the product of the test with the sine determinant is Schwartz, with transform supported in \([-a-\beta,a+\beta]^s\). Indeed each coordinate acquires a difference of two interval frequencies. Repeated sites have zero determinant. If \(a+\beta<1\), shifted Poisson summation gives \eqref{match} at every fixed offset. This proves \((0,1/2]\subset S_\infty\) and \thm{uniform}(iii), since a fixed finite list has some common \(\beta<1/2\) and we may take \(1/2<a<1-\beta\). Equality of the binary marginals on any \(k\) sites preserves this argument through order \(k\), for a fixed or independent offset.

\subsection{Ordinary sine cumulants}\label{cycles}
We use Fourier formulas for ordinary products, which include all coincidences of labels. We integrate densities on \(\sum_i t_i=0\) by eliminating one coordinate, with no surface factor, against smooth compactly supported frequency tests. For sine the first ordinary cumulant is \(a\) at zero. For \(k\ge2\) the ordinary cumulant density is
\begin{equation}\label{cumulant}
 C_{a,k}(t)=\sum_{\pi}\,(-1)^{|\pi|-1}
     \sum_{\sigma\ {\rm cyclic\ on}\ \pi}(a-R_\sigma)_+ .
\end{equation}
Here \(\pi\) ranges over set partitions of the \(k\) slots. Replace each block by its total frequency. Along the cyclic order \(\sigma\), let \(R_\sigma\) be the range of the partial sums, starting at zero. It is independent of the starting block.

To see this, expand the sine factorial determinant in permutations. The cycles are its connected factors. In an ordinary product, first group equal labels by a partition and then group the resulting blocks by cycles. The terms belonging to a single cycle give exactly the ordinary cumulant, by the moment--cumulant formula. Inserting the interval representation of \(K_a\) and integrating each position imposes the block frequency differences on successive interval variables. The remaining variable ranges over an intersection of translates of the projection interval. The intersection has length \((a-R_\sigma)_+\). This proves \eqref{cumulant}, including the one-block term. The changes of variables have unit Jacobian. Equivalently one may apply Fourier inversion to Schwartz tests first, including tests linking different slots.

One estimate will serve twice, for uniformity in the intensity and for passage to a stationary law. For \(k\ge2\),
\begin{equation}\label{minslot}
 |C_{a,k}(t)|\le c_k\min_i |t_i| .
\end{equation}
Fix a slot \(i\). Whenever \(\{i\}\) is a block, merge it into its cyclic predecessor. The inverse splits \(i\) off from its block and inserts it as a singleton immediately after that block. This pairs all terms in \eqref{cumulant} with opposite signs. Start both walks just before the affected block. The split inserts one partial sum at distance \(|t_i|\) from the next and leaves the others unchanged. Thus the range, and hence \((a-R_\sigma)_+\), changes by at most \(|t_i|\). Summing over pairs and minimizing in \(i\) gives \eqref{minslot}. In particular the densities are bounded on compact sets independently of \(a\).

For \(k=2\) the result is \(\min(a,|t_1|)\). For \(k=3\) and \(\max |t_i|<a\) the density vanishes. Indeed the two cyclic ranges of the three singleton blocks are both \(\max |t_i|\), and \(\sum |t_i|=2\max |t_i|\) on the plane.

We use the following fourth-order instance of the small-frequency pairing identity \cite[Theorem 7.4 in the preprint]{Rodgers}, with a direct calculation to fix the support convention. For \(u,v,w,z>0\) with \(u+v=w+z=s<a\), the total absolute frequency is \(2s<2a\). This strict inequality persists on a small product neighborhood. On the zero-total plane one has
\begin{equation}\label{four}
 C_{a,4}(u,v,-w,-z)=0 .
\end{equation}
For a direct count put \(m_0=\max(u,v,w,z)\). All ranges are at most \(s\). The sums of ranges for two, three and four blocks are, respectively,
\[
 2s+2m_0,\qquad 2(3s+2m_0),\qquad 4s+2m_0 .
\]
For two blocks use the four singleton splits and the three pair splits, with
\(|u-w|+|u-z|=2m_0-s\). For three blocks, the two like-sign merges each give range \(s\), and the other four give the maxima of the two remaining magnitudes. These maxima sum to \(2m_0+s\), as is seen by putting the largest magnitude first. Each occurs in two cyclic orders. For four blocks the four adjacent-sign cycles have range \(s\) and the two alternating cycles have range \(m_0\). The alternating sum is zero. Thus in the ordinary fourth moment only the two pairings across signs remain.

\subsection{Three orders at every spacing \texorpdfstring{\(k/2\)}{k/2}}\label{three}
Let \((Y_j)\) have the sampled law \(P_{1/2}\). For an integer \(m\ge0\) put \(N_j=m+Y_j\) at intensity \(a=m+1/2\). For an integer \(m\ge1\) put
\[
 N_j=m+V(2Y_j-1)\qquad(a=m),\qquad
 \PP(V=1)=\PP(V=-1)=1/8,\quad \PP(V=0)=3/4 ,
\]
using one independent \(V\) for the whole array. Both laws are stationary, nonnegative and integer-valued. Use an independent uniform offset.

In both cases the counts have mean \(a\) and covariance sequence
\[
 \gamma_0=1/4,\qquad
 \gamma_j=\begin{cases}-(\pi j)^{-2}&j\ \text{odd},\\
             0&j\ne0\ \text{even}.\end{cases}
\]
Indeed \(4\E V^2=1\), and for \(Y\) the distinct-site covariances are \(-|K_{1/2}(j)|^2\). The entries of this sequence are the Fourier coefficients of \(|t|\) on \(I\), including its constant coefficient. All centered third moments vanish. For integer \(a\) this follows by symmetry of \(V\). For \(Y\), inclusion--exclusion gives the hole kernel \(I-K_{1/2}\) on integer sites. This is \(K_{1/2}\) conjugated by the signs \((-1)^j\), so \(1-Y\) has the same law as \(Y\).

At a fixed offset the ordinary mean of a one-slot statistic equals \(a\) times its integral. The covariance of two such statistics has multiplier \(|t|\) on total zero by the absolutely summable covariance series. No other integer total lies in the two-slot band. The centered third moment vanishes. Section~\ref{cycles} gives exactly these sine values for \(a\ge1/2\). Products of slot tests suffice by smooth Fourier series on a compact subbox with interior cutoffs, converging in the Schwartz topology.

For factorial moments subtract the coincident label in degree two. In degree three subtract the three pair identifications and add twice the full identification. Summing a common integer translate and integrating the uniform offset restricts each term to real total zero. On this plane a merged pair has frequency opposite to the untouched slot and hence inside \(I\). Thus both the pair and the remaining slot lie in the band where the ordinary covariance is known. The completely merged term uses only intensity. This proves \(k/2\in S_3\) for all integers \(k\ge1\), in particular \(1\in S_3\).

\step{Why we average the offset}Before uniform averaging, on the total-one plane all three frequencies are positive. The ordinary third moment there is zero. The three pair identifications contribute covariance multipliers \(\xi_1,\xi_2,\xi_3\) since the merged frequency is \(1-\xi_i\) modulo the grid. The full identification enters twice, contributing \(2a\). Thus the factorial density there is \(\ee(\theta)(2a-1)\) at offset \(\theta\), with the conjugate on total minus one. For these arrays at \(a>1/2\), an independent offset preserves the third-order match exactly when \(\E\ee(\Theta)=0\).

\subsection{Cell bounds and averages of translates}\label{local}
A nonnegative \(u_0\in\cD_1\) dominating one on \([0,1]\) is obtained by squaring the modulus of a sufficiently dilated narrow-band Schwartz function nonzero at zero and rescaling. If order \(p\) agrees on nonnegative tests, testing all translates of \(u_0^{\otimes p}\) gives
\[
 \sup_y\E\big(X([y,y+1])\big)_p\le (a\norm{u_0}_1)^p
\]
by the Gram determinant bound. Since \(n^p\le C_p(1+(n)_p)\), cell counts are uniformly bounded in \(L^p\). In particular \(\sup_j\E N_j^p<\infty\). Hölder's inequality and summable Schwartz envelopes on product cells put \(\orderstat{r}(|f|)\) in \(L^{p/r}\) for \(r\le p\), uniformly over translates of each Schwartz function \(f\). The same applies to the unshifted measure \(X_0=\sum_jN_j\delta_j\).

\begin{lem}[Covariance of translates]\label{cov}
Let \(a>0\), \(r\ge1\), and suppose the law matches through \(2r\). For \(f\in\cD_r\) put \(Z_n=\orderstat{r}(f_n)-L_{a,r}(f)\). Then
\begin{equation}\label{decay}
 |\E Z_n\overline{Z_l}|\ll_{a,r,f}(1+|n-l|)^{-2}.
\end{equation}
Consequently the mean of \(Z_n\) over any \(M\) distinct integer translates has squared \(L^2\) norm \(O_{a,r,f}(M^{-1})\).
\end{lem}
\begin{proof}
We give the argument of \mbox{\cite[Lemma 2.2]{Kim}} to track the number of labels. Split the product into two cases according to whether any label occurs on both lists. The disjoint-label part transfers to the sine determinant at order \(2r\). Permutations preserving both lists cancel the product of the means. Each remaining permutation has at least two edges crossing between the lists. For \(d=|n-l|\ge1\), within \(d/4\) of the respective centers each crossing costs \(O(1/d)\) by the kernel bound. Outside this region Schwartz decay and the determinant bound give \(O_A((1+d)^{-A})\) for every \(A\).

A shared label is at distance at least \(d/2\) from one center. Extract arbitrary decay there while retaining summable envelopes. The cell bound controls the remaining sums also at \(d=0\). Thus shared labels require no transfer of merged frequencies outside \(I\). Summing \eqref{decay} by rows proves the last assertion. This proof requires no stationarity.
\end{proof}

\clearpage
\section{A common separating statistic above the threshold}\label{excl}
Fix \(\eta>0\) and put \(a_0=1/2+\eta\). We seek a triple with zero sine mean whose average must correlate with the common phase \(\ee(\Theta)\) if four orders agree at \(a\ge a_0\). At each fixed spacing, six orders would force that average to vanish in mean square by Lemma~\ref{cov}. To separate the whole ray with the same tests, we fold the shared labels into the band and choose one averaging length for all \(a\ge a_0\).

\subsection{Choosing the frequencies}
On the plane of total frequency one, let the first two frequencies sum to \(s\). The third frequency \(1-s\) lies in \(I\) only if \(s>1/2\). The separation estimate loses \(2(s-1/2)\) and a second term \(G_s\) from the two fourth-moment pairings. We take \(s\) near \(1/2\) and choose a near-minimizing split to make both small.
Choose a short interval \(J\Subset(1/2,\min(a_0,1))\) and a real \(\psi\in C_c^\infty(J)\) with \(\int\psi^2=1\). We can choose smooth real symmetric splits \(f_s(u)=f_s(s-u)\), of integral one, supported compactly in \(s-1/2<u<1/2\), so that
\begin{equation}\label{small}
 G_s=\int 2u(s-u) f_s(u)^2\dd u,\qquad
 \int_J\psi(s)^2\{2(s-1/2)+G_s\}\dd s < \eta .
\end{equation}
Both \(u\) and \(s-u\) on the support can be kept at distance greater than \(|J|\) from the endpoints of \((0,1/2)\). At fixed \(s\) the infimum of \(G_s\) is
\[
 \left(\int_{s-1/2}^{1/2}\frac{\dd u}{2u(s-u)}\right)^{-1}
 =\frac{s}{\log((1/2)/(s-1/2))}\longrightarrow0
 \quad(s\downarrow1/2).
\]
By Cauchy--Schwarz, \(1=(\int f_s)^2\le G_s\int[2u(s-u)]^{-1}\dd u\) on this interval. Normalized symmetric smooth truncations of the reciprocal weight approach equality. First choose one interior \(s\) and split with strict slack. Translate the split about \(s/2\) as \(s\) varies and then shrink \(J\). One may take both functions nonnegative.

\subsection{Folding the two shared labels}
Let \(s,s'\) run through \(J\). The frequencies \(u,v\) of the pair will sum to \(s\), and the third frequency will be \(1-s'\). For instance \(u=v=0.26\) and \(1-s'=0.48\) give total one. Identifying the first and third labels gives \(0.74\), which lies outside \(I\) but equals \(-0.26\) modulo one. This is the only kind of reduction we shall need. Define
\begin{equation}\label{packet}
 D(u,v)=\psi(u+v)f_{u+v}(u),\qquad
 g(y)=\psi(1+y),\qquad H(u,v,x)=D(u,v)g(-x).
\end{equation}
Use zero extensions. Let \(B_n,W_n,T_n\) be the order-two, order-one and order-three factorial statistics of the inverse transforms of \(D,g,H\), respectively, translated by \(n\in\Z\) as in \eqref{VM}. For the first calculation take a finite configuration \(C\) at offset \(\theta\). Put \(\zeta=\ee(\theta)\). Then
\begin{equation}\label{fold}
 B_n\overline{W_n}=T_n+\zeta P_n .
\end{equation}
In the product, a third distinct label gives \(T_n\), even when two positions coincide. The two possible identifications give the pair statistic \(P_n\) whose Fourier test before translation is
\[
 \int_{\R}H(u,v,1+p-u)\dd u
  +\int_{\R} H(p,v',1+v-v')\dd v'
 \quad\text{at }(p,v).
\]
Indeed, at any point \(z\) of the grid, \(\ee(z-n)=\zeta\). In the first term we replace \(u+x\) by \(p=u+x-1=-v+s-s'\), with \(s=u+v,\ s'=1-x\) in \(J\). This keeps \(p\) in \((-1/2,0)\). The second identification has the same margin. We use this definition of \(P_n\) on every process, including sine. Identity \eqref{fold} is used only on a grid.

\step{Cancelling the offset}Write \(\av\) for the average over \(1\le n\le M\). The relation \(\av T=\av(B\overline W)-\zeta\av P\) lets us cancel the cross term in \(\av|B+\zeta W|^2\) by completing a second square. The first line below defines \(Q\) for every configuration and the second holds on the lattice.
\begin{align}
 Q&=|\av T|^2+\eta\,\av\bigl(|B|^2+|W|^2+2\Rea P\bigr)+\eta^2
       \label{qdef}\\
  &=|\av T-\eta\zeta|^2+\eta\,\av|B+\zeta W|^2\ \ge0
       \quad\text{on the grid}.\label{sos}
\end{align}
In particular \(Q\) can be evaluated on the sine process without choosing a phase. In expanding the three squared magnitudes in \eqref{qdef}, an identification between the two lists of distinct labels adds opposite-sign frequencies, each of magnitude below \(1/2\). Every merged slot therefore stays inside \(I\), also when the translation indices differ. The merged transforms are smooth compactly supported pushforwards under surjective linear maps. Taking real parts and symmetrizing now gives the tests of \thm{uniform}(i). In the triple square the orders are \(6,5,4,3\) according as the two triples share \(0,1,2,3\) labels. Only the disjoint term uses six.

\subsection{The sine expectation}
For \(a\ge a_0\) write \(b=\Ea|B_n|^2,\ w=\Ea|W_n|^2,\ d=-\Ea P_n\). Stationarity removes \(n\). The linear part of \eqref{qdef} has negative mean precisely when \(2d>b+w\). We calculate
\begin{equation}\label{expected}
 b=\int\psi^2(s)(s+G_s)\dd s,\qquad
 w=\int\psi^2(s)(1-s)\dd s,\qquad
 d=\int\psi^2(s)(2a-s)\dd s.
\end{equation}
For \(d\), the identity permutation in the pair determinant is absent since the untouched slot stays positive. The transposition restricts to \(s=s'\), contributing \(-(a-v)\) and \(-(a-u)\) in the two terms. Integrate the split to obtain the result. The one-variable formula for \(w\) uses \(1-s<a\).

For \(b\), on the continuous sine process write the factorial pair as the ordinary double sum minus the merged linear statistic of transform \(\psi\). The latter is used only for this evaluation, since its slot exceeds \(1/2\). Its variance integrates \(s\) against \(\psi^2\). The cross term vanishes by the third cumulant calculation, since its frequency magnitudes are \(u,v,s\), each below \(a\), and all avoid zero. The ordinary double square has two cross pairings by \eqref{four}. They give \(2\iint uv |D(u,v)|^2\dd u\dd v=\int\psi^2 G_s\dd s\). Thus
\begin{equation}\label{margin}
 2d-b-w=4(a-1/2)-\int\psi^2(s)\{2(s-1/2)+G_s\}\dd s>3\eta .
\end{equation}

For a fixed spacing the mean-square estimate follows from the usual covariance argument on the sine process. The next estimate has a stronger quantifier. The same averaging length must work even as \(a\) tends to infinity.

\begin{lem}[Uniform control of the triple]\label{raybound}
For the fixed \(H\) in \eqref{packet},
\(\sup_{a\ge a_0}\Ea|\av T|^2\le C_H/M\).
\end{lem}
\begin{proof}
First express each factorial triple separately as an ordinary triple minus its three ordinary pair identifications plus twice the full identification. All frequencies on the first list remain in a compact subset of \((0,\infty)\), and all on the conjugate list are negative. Merging preserves each list total. Expand each resulting ordinary moment into cumulants. Every surviving block must meet both lists, because its total frequency is zero. In particular all singleton means disappear, and \eqref{minslot} bounds every remaining density independently of \(a\).

Eliminate one negative variable per block. These equations have unit Jacobian, and all the positive variables are free. The translated and averaged integrand is bounded on a fixed compact box by a constant times
\[
 \left|\frac1M\sum_{n=1}^M \ee(nS)\right|^2,
 \qquad S=\text{sum of the positive frequencies}.
\]
Indeed the two totals have opposite signs and equal magnitudes. The integral in any one positive variable over a unit interval is \(1/M\). A fixed finite covering and the finite number of partitions prove the assertion. In fact the expectation is constant in \(a\) once \(a\ge3/2\). Every cyclic range is at most the positive sum of its block, bounded in turn by the original triple total \(S<3/2\). All positive parts in \eqref{cumulant} are then linear and their slopes cancel.
\end{proof}

Choose \(M\) so \(C_H/M\le\eta^2\). Equations \eqref{qdef} and \eqref{margin} give \(\Ea Q<-\eta^2\) simultaneously for \(a\ge a_0\). This proves \thm{uniform}(i). For a law matching through six, all these sums are absolutely integrable by Section~\ref{local}. Applying \eqref{sos} by truncation gives a contradiction. Thus \(S_6\subseteq(0,1/2]\).

\subsection{Where the sixth order enters}
For any hypothetical law matching through four at \(a\ge a_0\), the pair and singleton squares and \(P_n\) already have the values in \eqref{expected}. Hence \eqref{fold} and \(\Rea(z\overline w)\ge-(|z|^2+|w|^2)/2\) imply
\begin{equation}\label{firstproj}
 \Rea\E[\overline\zeta\,\av T]\ge d-(b+w)/2>3\eta/2,
 \qquad \zeta=\ee(\Theta).
\end{equation}
The triple itself has zero sine mean. Four orders would nevertheless force a positive correlation with the \emph{same} phase at every translate. This is why a signed projection can be large even when the mean is zero. Under six orders its mean-square average must tend to zero. We return to this particular test in Section~\ref{last}.

\section{Recovering lower orders and a pure sixth-order test}\label{desc}
Section~\ref{excl} used agreement through six. Can we recover the lower orders from the sixth alone? A sixth-order sum is blind to configurations with fewer than six particles. We must penalize a shortage of mass using only a constant and the top order. The sine determinant supplies this penalty through its negative two-cycle.

\subsection{Transfer to a finite list}
\begin{prop}[Transfer from one order]\label{recovery}
Fix \(p\ge2\), \(a>0\), a finite list of admissible tests of orders below \(p\), and \(\tau>0\). There are finitely many admissible order-\(p\) tests and \(\delta>0\) with the following property. Let \(X\) be any locally finite counting process whose expectations on these order-\(p\) tests are finite and differ from the corresponding sine values \(L_{a,p}\) by at most \(\delta\). Then each prescribed test \(G\) of order \(q<p\) satisfies \(\E\orderstat{q}(|G|)<\infty\) and \(|\E\orderstat{q}(G)-L_{a,q}(G)|<\tau\).

\end{prop}
\begin{proof}
Fix one test \(G\in\cD_q\), \(1\le q<p\). A positive probe measures the mass available to fill the empty slots. A signed probe controls its fluctuations using the same order. This also gives the pure separator in \thm{uniform}(ii). Call a functional \emph{affine of order \(p\)} if it is a constant plus one order-\(p\) factorial statistic. We construct a pure statistic \(T_L\) of order \(p\) and a real affine functional \(E_L\) of that order with
\begin{equation}\label{envelope}
 \big|\orderstat q(G)-T_L(X)\big|\le E_L(X),
 \qquad \Ea E_L=O_{a,p,G}(L^{-1/p}).
\end{equation}
The inequality is pointwise on all finite configurations, without a lattice restriction. We explain the controls for infinite configurations below.

\step{Two probes}Choose a real \(h\) of sufficiently narrow Fourier support with \(\int h=0\), \(\int h^2=1\) and \(h,b=h^2\in\cD_1\). A normalized derivative suffices. Write \(v_L(x)=L^{-1}v(x/L)\) for either probe, \(L\ge1\), and put \(W=X(b_L)\), \(c=\|b\|_\infty\). Then
\begin{align}
 P_b&=\orderstat p(b_L^{\otimes p})\ge(W-(p-1)c/L)_+^p,\label{pos1}\\
 P_h&=\orderstat p(h_L\otimes h_L\otimes b_L^{\otimes(p-2)})
       \ge-W^{p-1}/L. \label{pos2}
\end{align}
Each choice of a label removes at most \(c/L\) from the available \(b_L\)-mass. For the second estimate fix the last \(p-2\) labels. Over the remaining labels the two \(h_L\)-slots give the square of a real sum minus a sum of squares. The latter is at most \(W/L\) since \(h_L^2=b_L/L\).

By the Gram bound \(\Ea P_b\le a^p\). For the signed probe,
\begin{equation}\label{topwave}
 \Ea P_h=-\frac{a^{p-2}}L\int|\hz h(t)|^2(a-|t|/L)_+\dd t+O_{a,p,h}(L^{-2})
         =-a^{p-1}/L+O_{a,p,h}(L^{-2}).
\end{equation}
Indeed a singleton \(h\)-slot has zero integral. The only surviving permutation with \(p-1\) cycles transposes the two \(h\)-slots. Its integral follows from the overlap of two intervals of length \(a\). A cycle of size \(j\) with factors \(g_i=h\) or \(b\) costs at most
\(a\|\hz g_1\|_\infty L^{1-j}\prod_{i=2}^j\|\hz g_i\|_1\),
by bounding one factor in the Fourier representation of the kernel and integrating the remaining chain. All permutations with at most \(p-2\) cycles therefore contribute \(O_{a,p,h}(L^{-2})\).

\step{An affine penalty}For \(z\ge0\) set
\[
 \Phi(z)=(p-1)z^p-pa z^{p-1}+a^p .
\]
Expanding around the double root \(a\) gives
\[
 \Phi(z)=(z-a)^2\sum_{k=0}^{p-2}(k+1)a^{p-2-k}z^k
 \ \ge\ (z-a)^2\max(a,z)^{p-2}\ \ge\ |z-a|^p .
\]
Equations \eqref{pos1}--\eqref{pos2} give
\begin{equation}\label{concentration}
 R_L=(p-1)P_b+paL P_h+a^p+\frac{K}{L}(1+P_b)
       \ \ge\ \Phi(W),\qquad \Ea R_L=O_{a,p,h}(L^{-1}).
\end{equation}
Here \(K\) is independent of \(X,L\). Indeed \(W\le P_b^{1/p}+(p-1)c/L\), so \(W^p-P_b\le C_{p,c}(1+P_b)/L\) by the binomial theorem. For example \(C_{p,c}=(1+(p-1)c)^p-1\) suffices. Take \(K=(p-1)C_{p,c}\). The coefficients are now fixed independently of the configuration. The constant terms in the sine upper bound cancel by \eqref{topwave}. With errors at most \(\delta\le1\) in these two tests this also gives \(\|W-a\|_{L^p}\ll_{a,p,h}(L^{-1}+L\delta)^{1/p}\).

\step{Filling the unused slots}Choose \(u\ge0\) in \(\cD_1\) with \(|G(x)|\le\prod_i u(x_i)\). For instance sum the translates \(u_0(\cdot-j)\) from Section~\ref{local} with weights \(\sup_{\|x\|_\infty\ge(|j|-1)_+}|G(x)|^{1/q}\). Each weight bounds the required root on its coordinate cell. The weights decay rapidly, so the series converges in Schwartz space with common compact Fourier support. Write
\[
 U=X(u),\quad P_u=\orderstat p(u^{\otimes p}),\quad
 D=1+P_u+P_b,\quad l=p-q,\qquad
 T_L=a^{-l}\orderstat p(G\otimes b_L^{\otimes l}).
\]
Successive selection gives \(U^p+W^p\le C D\). In replacing \(a^l T_L\) by \(\orderstat q(G) W^l\), one forbidden equality removes a broad factor at cost \(c/L\). Summing over the \(ql+\binom l2\) possible equalities gives an error at most \((ql+\binom l2)(c/L)U^qW^{l-1}\). Replacing \(W^l\) by \(a^l\) costs at most \(lU^q(W+a)^{l-1}|W-a|\). Hence
\begin{align*}
 \big|\orderstat q(G)-T_L\big|
 &\le C\{D/L+D^{1-1/p}R_L^{1/p}\}\\
 &\le C' L^{-1/p}(D+L R_L)=:E_L .
\end{align*}
The last step uses \(D^{1-1/p}(LR_L)^{1/p}\le D+LR_L\). All constants can be chosen before \(L\), using \(U\le(1+(p-1)\|u\|_\infty)D^{1/p}\) and \(W+a\le(1+(p-1)c+a)D^{1/p}\). Crucially, both \(D\) and \(R_L\) are affine of order \(p\), so \(E_L\) is too. Now \(\Ea D=O(1)\) and \eqref{concentration} give \eqref{envelope}.

\step{Passing to expectations}Add to the list \(u^{\otimes p},b_L^{\otimes p}\) and \(m_L^{\otimes p}\) with \(m\in\cD_1\) a nonnegative majorant of \(|h|\) constructed as above. Finite expectations of these positive controls imply \(U,W,X(m_L)\in L^p\) by truncation and \eqref{pos1}. All signed sums in the proof now converge absolutely in \(L^1\) and almost surely by Hölder's inequality and domination. This includes \(\orderstat q(|G|)\). Thus the pointwise inequalities pass to the infinite process, including the reference. Their expectation estimates require only the listed tests.

Choose \(L\) large enough that \(2\Ea E_L<\tau/2\). For this fixed \(L\), include the tests in \(T_L,E_L\) and take \(\delta\) small enough that the sum of the absolute expectation errors for these two functionals is less than \(\tau/2\). Apply \eqref{envelope} on both sides. A finite union of lists and the smallest tolerance work for all the prescribed tests.
\end{proof}

\noindent\textbf{Why the sine reference matters.}
For a Poisson target of intensity one, mix the empty process and a Poisson process of intensity \(2^{1/p}\) with equal probabilities. Its order-\(q\) factorial measure is \(2^{q/p-1}\) times the target. Agreement holds at \(p\) and fails at every lower positive order. For the sine process the negative transposition in \eqref{topwave} enforces concentration.

\subsection{The spacing criterion and a single separating test}
\begin{proof}[Completion of Theorems~\ref{A} and~\ref{uniform}]
By Proposition~\ref{recovery} with arbitrarily small tolerances, agreement at \(p\ge2\) gives all lower orders for the same law. Thus \(S_{[6]}=S_6\). Sections~\ref{positive} and~\ref{excl} give \(S_6=S_\infty=(0,1/2]\). Since \(1\in S_3\), \(4\le k_*\le6\) follows. This proves \thm{A}.

For fixed \(a>1/2\) take \(\eta=a-1/2\) in \thm{uniform}(i). Apply \eqref{envelope} with \(p=6\) to its five lower-order tests. Symmetrize and take real parts. The affine sixth-order functional
\[
 Q_L^+(C)=\eta^2+C^{[6]}(F_6)+
       \sum_{s=1}^{5}\big(T_{L,s}(C)+E_{L,s}(C)\big)
       =c_L+C^{[6]}(F)
\]
dominates \(Q(C)\) on every finite configuration. On the sine process,
\[
 \Ea Q_L^+\le \Ea Q+2\sum_{s=1}^5\Ea E_{L,s}\le-\eta^2/2
\]
for large \(L\). Comparing with the nonnegative grid value and cancelling the constant gives
\(C^{[6]}(F)\ge L_{a,6}(F)+\eta^2/2\) for every finite configuration on a translated grid, proving (ii). Part (iii) follows from Section~\ref{positive}.
\end{proof}

\subsection{Why the pure test depends on the spacing}
A strict gap persists in a neighborhood of \(a\), by continuity of \(L_{a,6}(F)\) and the fact that the class of grid configurations is fixed. A finite cover therefore suffices on a compact subset of \((1/2,\infty)\). At large spacings the empty configuration gives a different constraint.

\begin{prop}[Pure tests on an unbounded set]\label{purelimit}
Let \(p\ge1\) and \(0\ne F\in\cD_p\) be real and symmetric. If \(C^{[p]}(F)\) is bounded below on all finite multisets on \(\Z\), then
\[
 \lim_{a\to\infty}a^{-p}L_{a,p}(F)=\int_{\R^p}F>0 .
\]
Consequently no finite list of fixed pure tests, used individually as in \thm{uniform}(ii), separates an unbounded set of spacings, even with spacing-dependent positive gaps.
\end{prop}
\begin{proof}
The normalized determinant lies in \([0,1]\) by the Gram bound and tends to one off the diagonals. Dominated convergence gives the limit. To see why its sign is strict, put independent Poisson counts of mean \(b\) at the integers. Write \(Y\) for the factorial sum and \(-K\le0\) for the given lower bound. The expected absolute sum is \(b^p\sum_{\mathbf k\in\Z^p}|F(\mathbf k)|<\infty\), since a site used \(j\) times contributes the factorial moment \(b^j\). Each finite window gives a finite multiset, so the almost sure limit of the absolutely convergent sums satisfies \(Y\ge-K\). Poisson summation in the open band gives \(\E Y=b^p\int F\). Letting \(b\) grow proves \(\int F\ge0\).

Suppose equality holds. Then \(\E|Y|\le2K\) for every \(b\). We recover the individual samples by varying the generating function on finitely many sites. Fix \(y_j\in[0,1]\) of finite support and put
\[
 g(v)=\sum_{\mathbf k\in\Z^p}F(\mathbf k)\prod_{i=1}^p(1+v y_{k_i}).
\]
The polynomial \(g\) stays fixed as \(b\) grows. To keep the exponential in the Poisson generating function bounded away from zero, set \(z=\exp(i/\sqrt b)-1\) and \(w_j=1+zy_j\). Each \(w_j\) lies on the chord from \(1\) to \(1+z\), so \(|w_j|\le1\). A site used \(m\) times contributes \(\E[(N_j)_m w_j^{N_j}]=(bw_j)^m\exp(b(w_j-1))\). Thus
\[
 \E\Big[Y\prod_j w_j^{N_j}\Big]=b^p\exp\Big(bz\sum_j y_j\Big)g(z).
\]
Since \(b\Rea z=-b|z|^2/2\ge-1/2\) and \(|z|\sim b^{-1/2}\), the bound on \(\E|Y|\) gives
\[
 |g(z)|=O_y(b^{-p})=O_y(|z|^{2p}).
\]
If \(g\) were nonzero, its first nonzero term at the origin would have degree at least \(2p\). But \(\deg g\le p\), so \(g\equiv0\). In particular the coefficient of \(v^p\) vanishes, giving \(\sum_{\mathbf k}F(\mathbf k)y_{k_1}\cdots y_{k_p}=0\). Varying the weights on each finite cube and using symmetry gives \(F(\mathbf k)=0\) for every integer tuple, including repetitions. Indeed a tuple of multiplicities \((m_j)\) gives the coefficient \(p!F(\mathbf k)/\prod_jm_j!\). These samples are the Fourier coefficients of \(\hz F\) on the unit cube up to sign. Uniqueness forces \(F=0\).

Finally any test separating even once has a finite lower bound, and the empty configuration requires a negative target. The zero test cannot separate. Each remaining candidate therefore fails for all sufficiently large \(a\). Taking the maximum of finitely many cutoffs proves the assertion.
\end{proof}

\section{A second proof from one count}\label{alternative}
Can one read the obstruction from a single site? We will show that four orders already fix the first two moments of a stationary count \(N\) above the threshold. The difference between its third factorial moment and the value required by six orders then takes the form
\[
                  \E\big[N(N-a-1/2)^2\big].
\]
The first two moments alone make this positive. The difficulty is to justify reading an individual site when the Fourier band is open and the original offset may depend on every count.

Write \(T\) for the count shift \((TN)_j=N_{j-1}\) and \(U\) for the uniform law on \([0,1)\). For stationary counts write \(\mathcal I_d\) for the completed invariant field of \(T^d\). Put \(X_\theta=\sum_j N_j\delta_{j+\theta}\) for a specified offset.

\begin{main}[Stationary representation at the same order]\label{station}
For \(a>0\) and \(m\ge2\), every spacing feasible through \(m\) has a representative with stationary counts and an independent uniform offset. If the original count marginal is stationary it can be retained. If the original offset is independent with law \(\nu\), one can instead retain that offset law, still independent, while making the counts stationary.
\end{main}

The assertion concerns existence at a fixed spacing. It does not preserve the original joint law in general. The proof must keep the highest available order under a weak limit.

\subsection{Uniform integrability without an extra order}\label{tailcell}
\begin{lem}[Uniform tails of cell counts]\label{ui}
Fix \(a>0\), \(m\ge2\) and set \(C_y=X([y,y+1))\). Across all laws matching through \(m\),
\[
 \lim_{R\to\infty}\sup_{X,y}\E\big[C_y^m\one_{\{C_y>R\}}\big]=0 .
\]
\end{lem}
\begin{proof}
A uniform bound on the \(m\)-th moment alone would leave open loss of mass in that moment under weak convergence. Averaging dilates to reduce variance is a device from rigidity proofs \cite[proof of Theorem 1.5]{Ghosh}. Here the probes must stay inside the test band after every label identification. At odd orders we transfer a product of the available degree before using Cauchy--Schwarz on the reference process. Take a nonnegative Schwartz function \(b\ge1\) on \([-1,1]\) with Fourier support in \([-\delta,\delta]\), \(m\delta<1/2\), by the construction in Section~\ref{local}. Translate all probes by \(y\), suppressed below, and put
\[
 g_J(x)=\frac1J\sum_{j=0}^{J-1}b(x/2^j),\quad B=X(b),\quad
 Z=X(g_J)-a\int g_J,\quad p=\lfloor m/2\rfloor.
\]
Ordinary moments of at most \(m\) of these probes transfer to sine. Indeed grouping repeated labels gives products of functions of total Fourier radius at most \(m\delta<1/2\) in each merged slot.

The factor \(B\) is needed only at odd orders. With \(B^0=1\), we claim
\begin{equation}\label{tailest}
 0\le\E W_J=\Ea W_J\ll_{a,b,m}J^{-p},\qquad W_J=B^{m-2p}Z^{2p}.
\end{equation}
It suffices to estimate the even moments of \(Z\) under sine. In fact \(\Ea Z^{2l}=O_{a,b,l}(J^{-l})\) for every fixed \(l\ge1\). To see this, a joint cumulant of \(k\ge2\) dilates at scales \(j_1,\ldots,j_k\) is \(O_{b,k}(2^{j_{\min}-j_{\max}})\). Eliminate a least-index slot on the zero-total plane. Its Fourier transform costs \(2^{j_{\min}}\|\hz b\|_\infty\), the remaining transforms have fixed \(L^1\) norms, and \eqref{minslot} applied to a largest index supplies \(O(2^{-j_{\max}})\). There are at most \(J(d+1)^k\) tuples of spread \(d\). Dividing by \(J^k\) and summing against \(2^{-d}\) bounds the cumulant of \(Z\) by \(O(J^{1-k})\). In the centered \(2l\)-th moment at most \(l\) blocks survive, which proves the estimate.

For even \(m\) this proves the claim. For odd \(m\) apply Cauchy--Schwarz on the sine side of \eqref{tailest}.
\[
 \E BZ^{2p}=\Ea BZ^{2p}\le(\Ea B^2)^{1/2}(\Ea Z^{4p})^{1/2}=O(J^{-p}).
\]
Only the reference law needs the higher moment. On \(C_y>R_J=2a(2^J-1)J^{-1}\int b\) we have \(Z\ge C_y/2\) and \(B\ge C_y\). Thus the desired tail at \(R_J\) is at most \(2^{2p}\E W_J\). Now \(R_J\to\infty\).
\end{proof}

\subsection{Averaging the grid}
The order of operations matters. We first average the original law in physical space. A bound on the two end intervals then lets us replace the joint law by a product.
\begin{proof}[Proof of \thm{station}]
Write \(P\) for the count marginal and \(Q_M=M^{-1}\sum_{n=0}^{M-1}(T^n)_*P\). Translate the original process by an independent uniform variable on \([0,M)\) for integral \(M\). The factorial expectations remain the sine values. For an order-\(s\) test \(f\), put \(F(u)=X_0^{[s]}(f(\cdot+u\one))\). Replacing the interval \([\Theta,M+\Theta)\) of integration by \([0,M)\) costs in expectation at most
\[
 M^{-1}\E\left(\int_0^1 |F(u)|\dd u+\int_M^{M+1}|F(u)|\dd u\right)
 =O_f(M^{-1})
\]
by Section~\ref{local}. The new law is \(Q_M\otimes U\). The bound does not condition the counts on the offset.

The product may match only approximately. In the original law \(N_j=X([j,j+1))\), so
\[
 \E_{Q_M}N_j^m\one_{\{N_j>R\}}
 =\frac1M\sum_{n=0}^{M-1}\E_P N_{j-n}^m\one_{\{N_{j-n}>R\}} .
\]
Lemma~\ref{ui} controls these tails uniformly in \(M,j\). Choosing coordinate cutoffs with summable tail probabilities gives tightness on \(\Z_{\ge0}^{\Z}\). Any weak limit \(Q\) along a subsequence is stationary by telescoping. On a finite window each statistic is continuous and grows at most as a constant times one plus the largest count to the power \(m\). The sum of the coordinate tails controls this maximum. Expectations therefore pass to \(Q\otimes U\), first on finite windows and then by summable Schwartz bounds on the whole line. One subsequence on count space serves all tests.

If \(P\) is stationary, \(Q_M=P\). For an independent original offset with law \(\nu\), integer translation gives exact matching for \(Q_M\otimes\nu\), so the same limit also works with \(\nu\).
\end{proof}

\subsection{Conditional identities and the missing frequency}\label{boundary}
In Sections~\ref{boundary}--\ref{residual} let \(a>1/2\) and let \(P\) be a stationary count law such that \(P\otimes U\) matches through \(m\). For any fixed \(d\ge1\), \(2s\le m\) and \(f\in\cD_s\), Lemma~\ref{cov} on translates \(dn\) gives
\begin{equation}\label{conditional}
 \E_P[X_\theta^{[s]}(f)\mid\mathcal I_d]=L_{a,s}(f)
 \quad\text{in }L^2(P),\qquad 0\le\theta<1 .
\end{equation}
Condition the averages on \(\mathcal I_d\) and the offset. All conditional terms agree since \(X_\theta^{[s]}(f_{dn})=X_\theta^{[s]}(f)\circ T^{-dn}\). Contraction gives \eqref{conditional} for almost every offset. The \(2s\)-th cell moment and summable Schwartz bounds give continuity in \(L^2(P)\), so it holds at every offset, including zero.

\step{Sampling finite site combinations}For a finitely supported real vector \(v=(v_j)\) put
\begin{equation}\label{interpolant}
 b_v(x)=\sum_j v_j\sinc(x-j),\qquad
 \sinc(x)=\frac{\sin(\pi x)}{\pi x},\qquad \sinc(0)=1 .
\end{equation}
Its multiplier on \(I\) is \(\sum_j v_j\ee(-jt)\). If \(\sum_j(-1)^jv_j=0\), this vanishes at both endpoints, \(b_v(x)=O_v((1+|x|)^{-2})\), and \(b_v(j)=v_j\). For example, the difference of the samples at sites \(0\) and \(2\) has this property.

To use such probes, replace \(b_v(x)\) by \(b_v((1-\epsilon)x)\check\omega(\epsilon x)\) with \(\omega\) real, even, smooth, of integral one and compactly supported in \((-1/4,1/4)\). The transforms are smooth with support in \(I\), uniformly bounded for \(0<\epsilon<1/2\), and converge on \(I\) to the multiplier. Quadratic decay is uniform in \(\epsilon\) for fixed \(v\). Under matching through four, the cell bounds give \(L^4\) convergence for a single sum and \(L^2\) for a pair, by summable domination and Hölder. The same domination works in \(L^1\) up to the available order, uniformly for bounded offsets. For sine, use the determinant bound. Always take \(\epsilon\downarrow0\) at fixed \(v\) first.

\step{What three orders can miss}At \(a=1\) take \(N_j=A_j+\one_{\{j\equiv R\pmod 2\}}\) with \(A\sim P_{1/2}\), an independent fair bit \(R\) and an independent uniform offset. These stationary counts have mean one and variance \(1/2\). The added covariance \((-1)^{i-j}/4\) is an atom at the missing frequency \(1/2\). Complementing \(A\) and flipping \(R\) reverses all centered counts, so third centered moments vanish. In Section~\ref{three} each merged pair after suspension has frequency opposite to the remaining slot, inside \(I\). Thus all three orders agree despite the extra atom.

The next result shows why the fourth order changes the picture. The author's half-lattice argument \cite[Theorem 1 and Lemma 2]{half} treats simplicity under real stationarity and the restriction \(\sum_i|\xi_i|<2\) in physical coordinates. Here we recover conditional covariances from the open box. By \thm{station} they hold also for any initially stationary count marginal.

\begin{prop}[Conditional covariance at order four]\label{condcov}
For \(a>1/2\), suppose stationary counts with an independent uniform offset match through four. Then for every \(d\ge1\) and \(i,j\in\Z\),
\begin{equation}\label{sitecov}
 \E[N_i\mid\mathcal I_d]=a,\qquad
 \operatorname{Cov}(N_i,N_j\mid\mathcal I_d)=
 \Gamma_{ij}:=\int_I\ee((i-j)t)|t|\dd t .
\end{equation}
In particular \(\E(N_0)_2=(a-1/2)^2\).
\end{prop}
\begin{proof}
\step{Remove the alternating component}For even \(L\) set
\[
 w_L=L^{-1}\sum_{j=0}^{L-1}(-1)^j\delta_j,\qquad
 v_{i,L}=\delta_i-(-1)^i w_L,\qquad
 Y_L=\sum_j w_L(j)N_j .
\]
The correction cancels exactly the alternating sum of \(\delta_i\). The mean ergodic theorem for the two-step shift gives
\[
 Y_L\longrightarrow Y=\E[(N_0-N_1)/2\mid\mathcal I_2]\quad\text{in }L^4 .
\]
Indeed \(Y_L\) averages translates of \((N_0-N_1)/2\) over consecutive pairs. At offset zero \(b_{v_{i,L}}\) therefore reads \(N_i-(-1)^iY_L\), with limit \(N_i-Y_i\), \(Y_i=(-1)^iY\). The product weights \(v_{i,L}v_{j,L}\) converge in \(\ell^1\) to \(\one_{\{i=j\}}\delta_i\) since \(\|w_L\|_2=L^{-1/2}\). The multipliers are bounded by two and converge at every interior frequency to \(\ee(-it)\), where \(i\) denotes the site index.

First take \(d\) even. By \eqref{conditional} for one slot, \(\E[N_i\mid\mathcal I_d]=a+Y_i\). For two slots subtract the shared label from the product of the two sampled statistics. The shared-label term tends to \(\one_{\{i=j\}}N_i\) in \(L^4\) by the product-weight bound. The limiting sine factorial expectation is
\[
 a^2-\int_I\ee((i-j)t)(a-|t|)\dd t
 =a^2-a\one_{\{i=j\}}+\Gamma_{ij}.
\]
Here \(a>1/2\) and dominated convergence applies to the bounded multipliers. The singleton value at frequency zero is exactly one. Restore the shared label and use \(\mathcal I_d\)-measurability of \(Y_i\). Subtracting \(Y_i\) does not change conditional covariances, so we obtain the matrix
\begin{equation}\label{alternating}
 \big[\Gamma_{ij}+\one_{\{i=j\}}Y_i\big]_{i,j\in\Z}.
\end{equation}

\step{Two directions suffice}On \(0,\ldots,L-1\) for even \(L\) compress this positive semidefinite matrix to the unit vectors \(u_i=L^{-1/2}\), \(v_i=(-1)^iL^{-1/2}\). The cross term of \(\Gamma\) vanishes by reversal. The added diagonal has zero diagonal entries after compression and cross term \(Y\). Hence
\[
 Y^2\le (u^*\Gamma u)(v^*\Gamma v).
\]
The factors are Fejér averages of the continuous periodic extension of \(|t|\) at \(0\) and \(1/2\), and tend to \(0\) and \(1/2\) respectively. All even lengths can be used on a common full-measure set. Thus \(Y=0\). For any \(d\), first use \(2d\) and then condition on \(\mathcal I_d\). Since the conditional means are constant, this gives \eqref{sitecov}. Finally \(\Gamma_{00}=1/4\).
\end{proof}

\subsection{A positive discrepancy at one site}\label{single}
Continue with a stationary representative matching through four, at \(a>1/2\). Put \(N=N_0\), \(b_L=b_{v_{0,L}}\) for the interpolant of \eqref{interpolant}, and
\[
 M_L(\theta)=\E_P X_\theta^{[3]}(b_L^{\otimes3}),\qquad
 \overline M_L=\int_0^1 M_L(\theta)\dd\theta.
\]
Here \(L\) is even. We compare the value at zero with the average over a period.

\step{At zero}Write \(B=\sum_j v_{0,L}(j)N_j\) and \(R_k=\sum_j v_{0,L}(j)^k N_j\). We know \(B\to N\) in \(L^4\) since \(Y=0\). The weights for \(k=2,3\) converge to \(\delta_0\) in \(\ell^1\), so \(R_k\to N\) in \(L^4\) as well. Removing repeated labels gives
\[
 M_L(0)=\E_P(B^3-3BR_2+2R_3)\longrightarrow\E_P(N)_3 .
\]

\step{On average}The suspension gives the sine value. Its first three factorial cumulants for this probe tend to
\begin{equation}\label{factorialcut}
 a,\qquad \tfrac14-a,\qquad
 \int_{u,v,-u-v\in I}2\big(a-\max(|u|,|v|,|u+v|)\big)\dd u\dd v
 =\tfrac32a-\tfrac12 .
\end{equation}
The multipliers converge boundedly to one on \(I\) and equal one at zero. The two connected three-cycles have the same range, whose sublevel region at \(0\le t\le1/2\) has area \(3t^2\). Converting cumulants to the third factorial moment gives
\[
 \overline M_L\longrightarrow a^3+3a(1/4-a)+3a/2-1/2=(a-2)(a-1/2)^2.
\]

\step{The gap}Insert \(\E_P N=a\), \(\E_P N^2=a^2+1/4\) and expand the square. Cauchy--Schwarz with weight \(N\) gives
\begin{equation}\label{onesquare}
 \begin{aligned}
 \lim_{L\to\infty}\big(M_L(0)-\overline M_L\big)
 &=\E_P[N(N-a-1/2)^2]\\
 &\ge\frac{(\E_P[N(N-a-1/2)])^2}{a}
 =\frac{(a-1/2)^2}{4a}>0 .
 \end{aligned}
\end{equation}
Under agreement through six, apply \eqref{conditional} with \(s=3\) to the smooth approximants and pass to the limit at fixed \(L\). Then \(M_L(0)=\overline M_L\), contradicting \eqref{onesquare}. This proves \(S_6\subseteq(0,1/2]\) without the frequency split. Proposition~\ref{recovery} still supplies the passage from order six alone.

\subsection{What remains at orders four and five}\label{residual}
For a stationary count law with the requisite moments, the expectation of an order-\(s\) test is periodic in the offset. Testing the common translate against a Schwartz function restricts its Fourier support to sums of the slot frequencies, by the cell bound. Thus only integers in \((-s/2,s/2)\) can occur. For each fixed \(L\) the uniform approximation following \eqref{interpolant} preserves this finite-dimensional space. In particular \(M_L\) has only modes \(0,\pm1\). Through four or five, suspension fixes the constant term \(\overline M_L\). By \eqref{onesquare} the other two coefficients must sum in the limit to at least \((a-1/2)^2/(4a)\). The bound concerns the factorial moment \(M_L\), which includes the corrections for repeated labels.

\section{What four orders reveal about the original offset}\label{origoff}
We return to the original joint law in \eqref{grid}. Replacing it by the uniform suspension of \thm{station} would erase the very dependence we wish to measure. Set
\[
 \zeta=\ee(\Theta),\quad \mu=\E\zeta,\quad
 \mathcal F_N=\sigma(N_j:j\in\Z),\qquad
 \mathcal T_{\pm}=\bigcap_{k\ge1}\sigma(N_j:\ \pm j\ge k).
\]
Use the completed fields on count space, pulled back to the joint space. For stationary counts write \(\mathcal I_d\) for the field invariant modulo null sets under \(T^d\).

\begin{main}[A fourth-order constraint on the original offset]\label{phase}
Suppose \(a>1/2\) and the law matches through four. For each of \(\mathcal G=\mathcal F_N,\mathcal T_+,\mathcal T_-\) separately,
\begin{equation}\label{phasebound}
 (4a-1)|\mu|\le \norm{\E[\zeta\mid\mathcal G]}_2\le1.
\end{equation}
If the count marginal is stationary, the same holds for \(\mathcal G=\mathcal I_1\), without any joint stationarity assumption.
\end{main}

A trivial tail on either side, an independent offset, or stationary ergodic counts force \(\mu=0\). In general \(|\mu|\le(4a-1)^{-1}\). Whether any law satisfies the hypothesis of \thm{phase} remains open.

For a specified translate, \(|\mu|=1\) violates \eqref{phasebound} when \(a>1/2\). Proposition~\ref{recovery} thus rules out even agreement at order four alone. This recovers the Nyquist obstruction of Lagarias and Rodgers \cite[Theorem 1.8(iii)]{LR} in the open box without prior moment bounds.

Why does either tail suffice? The fold \eqref{fold} uses the same phase at every translate. Averaging toward one end makes the other end irrelevant. Four orders bound a linear functional of the triple, without the sixth-order estimate of Lemma~\ref{raybound}.

\subsection{Removing an offset in a translation average}\label{telescope}
We give one identity for both the fourth-order constraint and the example in Section~\ref{last}. For \(X_\theta=\sum_j N_j\delta_{j+\theta}\), let \(A_M^\theta(f)\) denote the average in \eqref{VM} on \(X_\theta\). Suppose the support of \(\hz f\) meets no integer total except possibly \(q\). For \(S=\sum_i\xi_i\) put
\[
 \hz g_\theta(\xi)=\frac{\ee((S-q)\theta)-1}{1-\ee(-S)}\,\hz f(\xi).
\]
At \(S=q\) the singularity is removable. On the support all other poles are a positive distance away, so the \(g_\theta\) are uniformly Schwartz for \(0\le\theta\le1\). Telescoping gives
\begin{equation}\label{ends}
 \ee(-q\theta) A_M^\theta(f)-A_M^0(f)
 =M^{-1} X_0^{[r]}\big((g_\theta)_1-(g_\theta)_{M+1}\big).
\end{equation}
Under a uniform local \(r\)-moment bound this costs \(O_f(M^{-1})\) in \(L^1\), even at the random \(\theta=\Theta\). For binary counts the bound is uniform in the path. Averages over \(-M,\ldots,-1\) change only the endpoints.

\subsection{Four orders constrain each tail separately}\label{tails}
\begin{proof}[Proof of \thm{phase}]
Fix \(a>1/2\) and a split in \eqref{packet} with \(J\Subset(1/2,\min(a,1))\). Keep it fixed as \(M\to\infty\). Recall from \eqref{expected} that \(b,w,d\) are the sine means of \(|B|^2,|W|^2,-P\), respectively. Lemma~\ref{cov} gives
\begin{equation}\label{twolow}
 \av P\longrightarrow-d,\qquad \av |W|^2\longrightarrow w
 \quad\text{in }L^2,\quad\text{with errors }O(M^{-1/2}).
\end{equation}
Indeed \(P\) is a pair statistic. In \(|W|^2\) the distinct-label term uses two slots and the singleton has transform supported in \(J-J\subset I\). We use only the expectation \(\E\av|B|^2=b\).

Let \(U_M=A_M^0(\check H)\). The triple in \eqref{packet} has only the integer total \(1\) on its support. Equations \eqref{ends}, \eqref{fold} and \eqref{twolow} give
\begin{equation}\label{Uform}
 U_M=d+\overline\zeta\,\av(B\overline W)+o_{L^1}(1),
 \qquad \E[\zeta U_M]=O(M^{-1}).
\end{equation}
Here \(\E T_n=0\) because its frequencies are positive. For every fixed bounded random variable \(h\), Cauchy--Schwarz on the product of the probability space and the uniform translate index yields
\begin{align}
 |\E[h(U_M-d)]|
 &\le \big(\E\av|B|^2\big)^{1/2}
       \big(\E[|h|^2\av|W|^2]\big)^{1/2}+o(1)\notag\\
 &\le \sqrt{bw}\,\norm{h}_2+o(1).\label{linearfunctional}
\end{align}
The second line uses \eqref{twolow}. There is no independence assumption on \(h\), and no square of the triple is taken.

\step{A limit seen from one end}Use positive translates for the right tail and negative translates for the left tail. The bounds above are the same in either direction. By Section~\ref{local}, \(U_M\) is bounded in \(L^{4/3}\). For each direction separately, take a weakly convergent subsequence with limit \(U_*\) in that space. By \eqref{Uform} and \eqref{linearfunctional},
\begin{equation}\label{weakball}
 \E[\zeta U_*]=0,\qquad \|U_*-d\|_2\le\sqrt{bw}.
\end{equation}
For the norm, test against all bounded \(h\) and use \(L^2\) duality. It is the limit that lies in this ball. We used no uniform second moment of the triples.

For positive translates restrict all labels in \(U_M\) to sites \(j\ge k\). At fixed \(k\) the \(L^{4/3}\) cost is \(O_{H,k}(M^{-1})\). There are finitely many centers below \(k\), and beyond \(k\) a discarded index gives a summable Schwartz tail in the distance to \(k\), by the product cell estimate of Section~\ref{local}. The subspace of functions of those sites is weakly closed. Choose a version \(u_k\) of \(U_*\) measurable with respect to \(\sigma(N_j:j\ge k)\) for each \(k\). The limit of \(u_k\), set to zero wherever it fails to exist as a finite value, is measurable in every such field and equals \(U_*\) almost surely. Negative translates give left-tail measurability by the same argument with \(j\le-k\). In either direction \(U_*\) is a function of the counts. For stationary counts, shifting the average changes just two endpoints, so the limit is also invariant.

\step{Project the phase}For the appropriate field let \(\alpha=\E[\zeta\mid\mathcal G]\). Then \(\E[\alpha U_*]=0\), whence
\[
 d|\mu|=|\E[\alpha(d-U_*)]|\le\sqrt{bw}\,\|\alpha\|_2.
\]
Only now send the split center down to \(1/2\), approaching the infimum in \eqref{small} and shrinking \(J\) at each step. Then \(b,w\to1/2\) and \(d\to2a-1/2\). This proves \eqref{phasebound}, with the upper bound given by conditional contraction.
\end{proof}

In particular \(\E|\alpha-\mu|^2\ge8a(2a-1)|\mu|^2\). Equality in the cap \(|\mu|=(4a-1)^{-1}\) would make \(\zeta\) measurable in each one-sided tail separately.

\step{A joint bound}Put \(v=\E|\alpha-\mu|^2\). Any limit \(z\) of a subsequence of \(\E U_M\) in the chosen direction equals \(\E U_*\) for a further weak limit. For \(v>0\), Bessel's inequality applied to \(U_*-d\) and the orthonormal pair \(1,\overline{(\alpha-\mu)}/\sqrt v\) gives
\begin{equation}\label{joint}
 |z-d|^2+\frac{|\mu|^2}{v}|z|^2\le bw .
\end{equation}
The second coefficient is \(-\mu z/\sqrt v\) since \(\E[\alpha U_*]=0\). For \(v=0\) we have \(\mu z=0\) and just the first term is bounded by \(bw\).

\step{Exact invariance without stationarity}The same proof applies to the completed pullback \(\mathcal J\) of the Borel events invariant under \(T\) as sets. The point requiring care is the choice of a version. Work on count space with its marginal \(P\). For each integer \(l\), \(U_M\circ T^l-U_M\) has \(L^{4/3}(P)\) norm \(O_{H,l}(M^{-1})\) by the endpoint estimate. The \(4/3\) powers are summable, so the differences tend to zero almost surely simultaneously for all \(l\). By Mazur's lemma, convex combinations of successive tails of the weak subsequence converge in norm to \(U_*\) and along a subsequence almost surely. Take their common limit on the paths where the sums are defined and all translates have the same finite limit, and zero elsewhere. This is an exactly invariant Borel version. Thus the projection argument works for \(\mathcal J\) without assuming that a shift preserves null sets.

\section{Changing the next correlation by moving particles}\label{paths}
Return to \(0<a\le1/2\). Can we keep the first six correlations of the sampled law and change the seventh? Under \(\Pa\) the other counts determine any single count almost surely \cite[Theorem 1.5]{Ghosh}. We therefore vary neighboring counts together.

In a three-layer path model with middle layer distributed as \(\Pa\), a path moving right once may take either of two routes. Forgetting the route on selected pairs leaves fair bits. Coupling \(r\) of them by parity preserves all marginals on fewer than \(r\) sites.

Earlier examples preserve pair data at low density \cite[Corollary 4.3]{KLS} or finite marginals of Markov chains \cite{CH,Hamdan}. A one-site function of a stationary finite-state Markov chain has covariance given by a centered matrix coefficient. If it tends to zero, it decays exponentially by Jordan decomposition and Cesàro orthogonality of distinct unimodular exponentials. For \(\Pa\) the covariance at lag \(n>0\) is \(-\sin^2(\pi an)/(\pi n)^2\), and the squared sine has Cesàro mean \(1/2\). A Bernoulli isomorphism \cite{LS} need not preserve these coordinate laws.

Bufetov \cite[Theorem 1.6 in the preprint]{Bufetov} computes the change of density under finite permutations of the discrete sine process. Paper~I \cite[Section 6 and Supplement S9]{Kim} finds independent choices with varying probabilities in finite windows. Here one stationary environment supplies simultaneous, conditionally independent fair choices at positive density. We reuse them in Section~\ref{aver}.

\subsection{A source of independent choices}\label{coins}
\begin{lem}[Erased pairs]\label{erasures}
The sampled binary law \(\Pa\), \(0<a\le1/2\), has a representation with a stationary environment mixing at every finite order. The environment specifies disjoint pairs \(\{j,j+1\}\), \(j\in E\), with \(\varrho=\PP(0\in E)>0\), and fixes all remaining counts. Given the environment, independently for each pair, put its one particle at either site with equal probability.
\end{lem}

The path model specializes that of Borodin and Shlosman \cite[Theorem 1 and (2), (3), (8), (9)]{BS} with \(z=\exp(\pi i a)\) and \(\psi_k(u)=1+u\). The equal-time kernel is \(K_a\) on integer sites, and both steps have equal weight. Appendix~\ref{ringproof} constructs the law on finite rings and proves conditional independence after erasure in the limit.

The uniform laws on \(\{00,11\}\) and \(\{01,10\}\) agree on either bit alone. More generally, the parity sign
\(\chi(s)=(-1)^{\sum_i s_i}\), \(s\in\{0,1\}^r\),
sums to zero whenever a bit is free. This cancellation also occurs in combinatorial trades \cite[Lemma 4]{trades}.

\subsection{Grouping the erased choices}\label{groups}
Fix \(a,r\) as in \thm{branch}. By Lemma~\ref{erasures}, for some integer \(L\ge3\) any \(r\) sites with pairwise gaps greater than \(L\) belong to \(E\) simultaneously with probability at least \(\varrho^r/2\). Otherwise a sequence of exceptions with minimum gap tending to infinity would contradict mixing.

\noindent\textbf{Marking the sites.}
Enumerate all integer tuples
\[
 \tup_j=(0=z_{j1}<z_{j2}<\cdots<z_{jr}=d_j),\qquad z_{j,i+1}-z_{ji}>L .
\]
In a translate \(x+\tup_j\) of shape \(j\), call \(x\) the anchor. Assign iid marks to all sites independently of the environment. Use only those at erased starts. The mark \((j,i)\) has probability \(w_j/r\) for \(1\le i\le r\), where
\[
 w_j=c_{r,L}(1+d_j)^{-r-1},\qquad \sum_j w_j=1.
\]
At most \(\binom{D-1}{r-2}\) shapes have diameter \(D\), so the sum converges. Shape \(j\) forms a complete group at \(x\) if each \(x+z_{ji}\) is an erased start marked \((j,i)\). Groups are disjoint since a member and its mark determine \(j,i,x\). With \(p_j\) the completion probability at zero,
\begin{equation}\label{completion}
 p_j\ge(\varrho^r/2)(w_j/r)^r,\qquad\sum_j p_j\le1 .
\end{equation}

\step{Changing a group}Choose real amplitudes \(\beta_j(x)\) with \(|\beta_j(x)|\le2^{-r-1}\), deterministic or sampled independently of the marked environment. Conditional on these data use the probabilities
\begin{equation}\label{switch}
             2^{-r}+\beta_j(x)\chi(s),\qquad s\in\{0,1\}^r ,
\end{equation}
independently over complete groups. Unused erased pairs keep independent fair bits. These probabilities sum to one and are positive. One independent uniform randomizer per anchor suffices, in lexicographic order of the vectors. The rule is measurable since each mark specifies a single finite group to check. If the amplitudes are deterministic constants in \(x\), or form a stationary field mixing at every finite order independently of the other data, the counts mix at every finite order. Independent products preserve this property by cylinder approximation, and the counts form an equivariant factor.

\step{Two consequences of parity}A queried site sees at most one bit. A nonconstant term in the expansion of a conditional \(k\)-site probability has to see every bit in each group that supplies a factor \(\beta\). Thus its degree is at most \(\lfloor k/r\rfloor\), with each group used at most once. In particular the lower marginals through \(r-1\) always agree with \(\Pa\). If every amplitude is centered, they agree through \(2r-1\), even for correlated amplitudes.

At exactly \(r\) sites a change requires one occupied position from every pair of a single group. For symmetric \(f\in\cD_r\), conditional on the amplitudes and a fixed independent offset \(\theta\), the change from the sampled expectation is
\begin{equation}\label{master}
 r!\sum_{j,x}p_j\beta_j(x)\sum_{s\in\{0,1\}^r}\chi(s)
        f\big(\tup_j+s+(x+\theta)\one\big).
\end{equation}
The factor \(r!\) orders the labels. For general \(f\), sum over permutations. Since \(z_{j1}=0\), Schwartz decay in the first coordinate is summable in \(x\) uniformly in \(j,\theta\). Now \eqref{completion} gives absolute convergence.

\subsection{An analytic difference on the total-zero plane}
\begin{proof}[Proof of \thm{branch} assuming Lemma~\ref{erasures}]
Take \(t\in[-1,1]^\N\), \(\kappa_j=2^{-r-1}\exp(-1-d_j)\) and \(\beta_j(x)=t_j\kappa_j\). Denote the resulting law by \(P_t^*\). At zero we recover \(\Pa\). Each cylinder probability is continuous in \(t\) by the finite conditional polynomial and dominated convergence. Thus the map is weakly continuous, and \eqref{master} gives affinity at order \(r\).

Write \(c_j=\kappa_j p_j\) and \(\Delta_j=t_j-t'_j\). Integrate the common translate in \eqref{master} over \(\Z+[0,1)\). The difference of the suspended expectations is
\begin{equation}\label{response}
 \int_{\R^{r-1}}\hz f(\xi)
 \prod_{i=1}^r(1-\ee(\xi_i))
 \sum_{j\ge1}c_j\Delta_j\sum_{\pi\in\mathfrak S_r}\ee(\xi\cdot\pi\tup_j)
 \dd \xi_1\cdots\dd \xi_{r-1},
 \qquad \xi_r=-\sum_{i<r}\xi_i .
\end{equation}
Indeed the group sign sums give the product, and all permutations occur because labels are ordered. The exponential decay in \(d_j\) and \(\sum_j p_j\le1\) justify the exchanges and give a complex neighborhood of the real plane in which the series converges normally. The expression multiplying \(\hz f\) is real analytic in the frequency coordinates.

If no test distinguished the laws on some open patch, the density would vanish there. Smooth trace tests extend by a compact cutoff in the normal variable. The product in \eqref{response} is nonzero on a dense open set, so the analytic series would vanish everywhere. Its integer frequencies in \(r-1\) variables are all distinct. In fact two tuples giving the same frequency differ by a common translation, and their common minimum zero fixes that translation. Strict ordering then identifies both the tuple and the permutation. Fourier uniqueness forces every \(\Delta_j=0\). This proves injectivity and patch separation. Taking a real or imaginary part adds at most the reflected support. Symmetrizing adds its permutations. Compactness makes this continuous injection an embedding. Distinct stationary ergodic laws are mutually singular, by applying the ergodic theorem to a separating cylinder.
\end{proof}

This construction also explains the limit of \thm{station}. At \(r=m\) the equally weighted mixture of opposite parameters \(t,-t\), \(t\ne0\), matches through \(m\) with \(U\), by affinity. Neither ergodic component does. Passing to a stationary representative does not justify selecting a single component at the same order.

\section{The exact averaging threshold}\label{aver}

In the preceding mixture, averaging over the two signs restores the prescribed correlations. Integer translates of a single sample all share the same sign. How many orders force \(V_M(f)\to0\)?

\step{Two kinds of randomness}The parity rule \eqref{switch} with centered amplitudes preserves every marginal on \(2r-1\) sites. We first choose a random shape and use the same random sign for that shape across the lattice. This gives a persistent mean-square error for every active test. We then let the signs vary slowly to obtain arbitrarily slow convergence to the sine mean.

\subsection{The upper estimate and the exceptional tests}
Throughout this section we replace \(f\) by \(f_{\rm sym}\) and write \(f\) for that representative. This convention also applies to the quotient for inactive tests and to the factor \(r!\) below.

For \(Z_n=\orderstat{r}(f_n)-L_{a,r}(f)\), Lemma~\ref{cov} gives \thm{sharp}(i) directly. It applies to all spacings and to nonstationary couplings.

If \(f\) is inactive, put \(S=\sum_i\xi_i\). The quotient \(\hz f/(1-\ee(-S))\) extends smoothly with compact support across every integer plane by integrating the normal derivative of the numerator. Its inverse transform \(g\) gives \(f=g-g_1\). Translation invariance gives \(L_{a,r}(f)=0\), and
\(A_M(f)=M^{-1}\orderstat{r}(g_1-g_{M+1})\).
The uniform local moment bound yields \thm{sharp}(iv).

\subsection{Every active test detects a separated tuple}
In \eqref{response} averaging over the offset kept only the zero mode. In mean square the other modes can contribute too. For a fixed tuple \(y\in\R^r\), periodize the inner alternating sum in \eqref{master} along the diagonal. Unfolding one period gives its \(q\)-th Fourier coefficient \(D_q(y)\) for \(q\in\Z\), where
\begin{equation}\label{diff}
 G_q(y)=\int_{\R} f(y+u\one)\ee(-qu)\dd u,\qquad
 D_q(y)=\sum_{s\in\{0,1\}^r}\chi(s)G_q(y+s).
\end{equation}
\begin{lem}\label{detect}
For every active test, using its symmetrization in \eqref{diff}, there are \(q,j\) with \(D_q(\tup_j)\ne0\), using the same list of tuples as in Section~\ref{groups}.
\end{lem}
\begin{proof}
Choose \(q\in\Z\) with nonzero trace and set \(\xi_r=q-\sum_{i<r}\xi_i\). On \(I^{r-1}\) put
\[
 G(\xi')=\hz f(\xi)\prod_{i=1}^r(1-\ee(\xi_i)),\qquad
 \xi'=(\xi_1,\ldots,\xi_{r-1}).
\]
This function is smooth and compactly supported in the open cube. It is nonzero since the product is nonzero on a dense open set. Fourier inversion in \eqref{diff} gives, for \(k\in\Z^r\),
\begin{equation}\label{coefficients}
 D_q(k)=\int_{I^{r-1}}G(\xi')\,
     \ee\Big(\sum_{i<r}(k_i-k_r)\xi_i\Big)\dd\xi',
\end{equation}
since \(\ee(qk_r)=1\). Thus adding a common integer to all indices leaves \(D_q\) unchanged.

\par\Needspace{9\baselineskip}Assume \(D_q(k)=0\) whenever all pairwise gaps exceed \(L\). Fix \(k_r=0\). We remove the gap restrictions one index at a time. At step \(i\) we know vanishing whenever \(k_i,\ldots,k_r\) are pairwise more than \(L\) apart, with earlier indices arbitrary. Fix all indices except \(k_i\), requiring separation only among \(k_{i+1},\ldots,k_r\). Only the finitely many \(k_i\) within \(L\) of a later index can give a nonzero coefficient.

In \eqref{coefficients} integrate first in the other variables, leaving the factor \(\ee(k_i\xi_i)\) out. The resulting function of \(\xi_i\) has only finitely many nonzero Fourier coefficients and hence is a trigonometric polynomial. It vanishes near the endpoints of \(I\) by compact support, hence identically. This removes the restriction on \(k_i\). After \(i=1,\ldots,r-1\) all Fourier coefficients vanish, contradicting \(G\ne0\).

Take a separated tuple with nonzero coefficient. By symmetry we may sort its indices. Subtracting the smallest index gives one of the tuples in Section~\ref{groups}.
\end{proof}

\subsection{One law for all active tests}
Draw a single index \(J_*\) with probabilities \(2^{-j}\) and an independent fair sign \(\sigma\). Use \(\beta_j(x)=\sigma\kappa_j\one_{\{J_*=j\}}\) at every anchor, with \(\kappa_j\) from the proof of \thm{branch}. Use an independent uniform offset. At every set of at most \(2r-1\) sites the conditional polynomial has at most one perturbation factor. Averaging the sign removes it. Thus the stationary binary counts agree with \(\Pa\) on all these sites and the suspension matches through \(2r-1\). The resulting count mixture is nonergodic since its branches are distinct ergodic laws.

Condition on \(J_*=j\), the sign \(\sigma\) and \(\Theta=\theta\). The baseline mean equals \(L_{a,r}(f)\) even at fixed offset. The branch correction is independent of the integer translation \(n\) by stationarity. Equation~\eqref{master} and Poisson summation over the anchor give, with \(c_j=p_j\kappa_j\),
\begin{align*}
 \E[Z_n\mid j,\sigma,\theta]
 &=\sigma r!c_j\sum_{x\in\Z}\sum_s\chi(s)f(\tup_j+s+(x+\theta)\one)\\
 &=\sigma r!c_j\sum_{q\in\Z}\ee(q\theta)D_q(\tup_j).
\end{align*}
Only finitely many \(q\) occur. For each \(M\), conditional Jensen and orthogonality give
\begin{equation}\label{positivevar}
 V_M(f)\ge\sum_{j\ge1}2^{-j}(r!c_j)^2\sum_{q\in\Z}|D_q(\tup_j)|^2.
\end{equation}
The right side is finite by the Schwartz bounds and positive for each active test by Lemma~\ref{detect}. It need not be bounded away from zero uniformly in \(f\). The law was fixed before the test. Conditional on the branch and the offset, count ergodicity gives convergence in mean square to the displayed conditional mean. The uniform bound for binary counts allows integration over the conditioning variables. Thus the right side of \eqref{positivevar} is both the limit and the infimum over \(M\). The averages converge to a random variable whose squared distance in \(L^2\) from the sine mean is strictly positive for active tests. This proves \thm{sharp}(ii). By part (i) the mixture must fail some test at order \(2r\). All shared-label terms in the square agree with the sampled law by the site marginals.

\Needspace{14\baselineskip}
\subsection{Arbitrarily slow convergence under mixing}\label{slow}
For any stationary ergodic binary count law with the indicated \(2r-1\) site agreement and independent uniform offset, \(V_M(f)\to0\). At a fixed offset the mean is the sine mean by sampling. Apply the mean ergodic theorem to the count shift, then integrate over the offset using uniform Schwartz bounds.

How slow can this convergence be? For a given rate, Chalmoukis et al.\ \cite[Theorem 1.2, journal version]{rate} find a vector whose normalized error in Hilbert norm has infinite limsup. Here one mixing law must preserve the specified marginals and make the ratio of the squared error to the prescribed rate tend to infinity for every active test. For related work on tuplewise independence and mixing see \cite{Bradley,BP,Flaminio}.

Choose strictly increasing positive integers \(M_b\) such that \(\rho_M\le16^{-b}\) for \(M\ge M_b\). For each pair \(j,b\ge1\), take an independent stationary symmetric two-state Markov chain \((S_{j,b,x})_{x\in\Z}\) on \(\{-1,1\}\) with flip probability
\[
 \eps_b=\frac1{8b(M_{b+1}+1)}.
\]
Take these chains independent of the entire original construction. In \eqref{switch} set \(\beta_j(x)=\kappa_j U_{j,x}\), where
\[
 U_{j,x}=\sum_{b\ge1}2^{-b}S_{j,b,x}.
\]
It lies in \([-1,1]\) and is centered. Each probability for at most \(2r-1\) sites again has at most one perturbation factor. Its expectation is unchanged. Each chain mixes at every finite order by the Markov property and convergence of its transition matrix. The countable product has the same property by finite-coordinate approximation, and the resulting count law is a factor. This gives the claimed qualitative convergence.

Fix an active \(f\) and choose \(j,q\) by Lemma~\ref{detect}. Recall that \(c_j=p_j\kappa_j\) combines the completion probability and the amplitude scale. Define the rapidly decreasing sequence
\[
 h_l=r!c_j\sum_s\chi(s)\int_0^1 \ee(-q\theta)
               f(\tup_j+s+(l+\theta)\one)\dd\theta,\qquad
 \delta_f=\sum_{l\in\Z} h_l=r!c_jD_q(\tup_j)\ne0 .
\]
For a lower bound on the squared norm it suffices to take one inner product. Test the average against \(\ee(q\Theta)S_{j,b,0}\), which has norm one. All chains except \((j,b)\) disappear by independence and centering. The correlation at lag \(x\) in this chain is \(\lambda_b^{|x|}\), \(\lambda_b=1-2\eps_b\). Substitution of \(l=x-n\) in \eqref{master} gives
\[
 \E\!\left[(A_M(f)-L_{a,r}(f))\ee(-q\Theta) S_{j,b,0}\right]
 =\frac{2^{-b}}{M}\sum_{n=1}^M\sum_{l\in\Z}h_l\lambda_b^{|n+l|}.
\]
All sums converge absolutely. After removing \(2^{-b}\), the right side differs from \(\delta_f\) by at most
\[
 2\eps_b\sum_l (M+|l|)|h_l|=o(1)
       \qquad (M_b\le M<M_{b+1}),
\]
uniformly on the indicated interval, since \(1-\lambda_b^k\le2\eps_b k\). Thus the modulus after removal of \(2^{-b}\) is at least \(|\delta_f|/\sqrt2\) for all sufficiently large \(b\). Cauchy--Schwarz gives
\[
 \frac{V_M(f)}{\rho_M}\ \ge\ 
 \frac{4^{-b}|\delta_f|^2}{2\cdot16^{-b}}
 =\tfrac12\,4^b|\delta_f|^2
 \quad(M_b\le M<M_{b+1}).
\]
The starting index may depend on \(f\). The law depends only on \(a,r\) and the proposed rate. This proves \thm{sharp}(iii).

\clearpage
\section{What would decide the minimum?}\label{last}
Six orders suffice to decide whether a spacing is feasible. Six is also the exact threshold for averaging active triples at feasible spacings. A single triple illustrates why the second fact leaves the minimum in the first question open.
\begin{center}\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}p{.24\linewidth}p{.56\linewidth}l@{}}
\toprule
\textbf{Object} & \textbf{Conclusion} & \textbf{Theorem}\\
\midrule
Spacing \(a\) & Sixth-order feasibility is equivalent to the existence of one law for all orders. & \ref{A}\\
Given law & Agreement at six forces all lower orders. The same law can fail at seven. & \ref{A}, \ref{branch}\\
Active triple & At \(0<a\le1/2\), six is sharp for mean-square averaging. & \ref{sharp}\\
\bottomrule
\end{tabular}
\end{center}
\subsection{The same triple at two spacings}

Take the function \(f=\check H\) from \eqref{packet}. Use a nonnegative split and bump chosen for \(a_0=1/2+\eta\). Its only possible integer total is \(1\), and the symmetrized trace there is nonzero since \(x=1-u-v\) gives the factor \(\psi(u+v)^2\). At every \(a\ge a_0\), matching through four would force \eqref{firstproj} for all \(M\). The mean-square bound through six precludes this. At \(a=1/2\), \thm{sharp}(ii) gives a five-order match with \(\inf_M V_M(f)>0\) for this very test.

For this example the mean-square lower bound comes from the random branch. It need not imply the projected mean in \eqref{firstproj}. In fact for any test whose support meets only one integer total \(q\ne0\), the sine mean vanishes and counts with the sampled \(r\)-site marginals at \(a\le1/2\) have \(\E A_M^0(f)=0\). Even coupling the offset arbitrarily to these counts, \eqref{ends} gives
\(\E[\ee(-q\Theta)A_M^\Theta(f)]=O_f(M^{-1})\).
Thus changing only this coupling cannot produce the positive projected mean.

\subsection{The unresolved minimum}
If either remaining order is feasible above the threshold, \thm{station} supplies a stationary representative with an independent uniform offset. For that representative Proposition~\ref{condcov} fixes the second moments. For the original law \thm{phase} constrains a harmonic that can already be zero. Neither observation decides whether one law realizes all the required correlations.

Let \(E_s=S_s\cap(1/2,\infty)\). By \thm{A} and nesting there are exactly three alternatives,
\[
 \begin{aligned}
 k_*=4&\quad\Longleftrightarrow\quad E_4=\varnothing,\\
 k_*=5&\quad\Longleftrightarrow\quad E_4\ne\varnothing,\ E_5=\varnothing,\\
 k_*=6&\quad\Longleftrightarrow\quad E_5\ne\varnothing .
 \end{aligned}
\]
An example through five at a single spacing above half would settle \(k_*=6\). For \(k_*=5\) one would need an example through four above half and an exclusion at order five at every such spacing. The examples in Theorems~\ref{branch} and~\ref{sharp} all lie inside the admissible range. The remaining question is whether any law can meet the constraints at order four or five outside it.

\clearpage
\appendix
\section{Three layers on a ring and the erased pairs}\label{ringproof}
\begin{proof}[Proof of Lemma~\ref{erasures}]
The middle layer will have law \(\Pa\). A path that moves right once in two steps can often choose which step to take. We retain the endpoints and erase the time of the move.

Use \(U,m,N,h\) from Section~\ref{positive} and define
\[
 R_{xy}=\one_{\{y=x\}}+\one_{\{y=x+1\bmod N\}},\quad
 D_0=\operatorname{diag}_{k=-h}^h(1+\ee(k/N)),\qquad \lambda=\det D_0>0 .
\]
We have \(RU=UD_0\) and \(U^*R=D_0U^*\). For each sorted \(m\)-set \(X\) the determinant of \(U_X\) has constant phase, by the centered Vandermonde formula, with modulus
\[
 h_X=N^{-m/2}\prod_{\substack{x,y\in X\\x<y}}2\sin(\pi(y-x)/N).
\]
In a step minor \(R_{X,Y}\), two different perfect matchings would give an alternating cycle. The entire bipartite step graph is a single cycle and \(m<N\), so there is at most one matching. Its order is preserved up to a possible wrap, of sign \((-1)^{m-1}=1\). Thus the minor is zero or one. For three successive layers \(X,Y,Z\) take the mass
\begin{equation}\label{ring}
 \lambda^{-2}h_X\det R_{X,Y}\det R_{Y,Z}\,h_Z .
\end{equation}
Cauchy--Binet gives \(\sum_Y\det R_{X,Y}h_Y=\lambda h_X\) and its left analogue. Since \(\sum_X h_X^2=1\), \eqref{ring} is normalized and each layer has the binary law of the finite Fourier projection. Conditional on its endpoints every admissible path collection has equal weight.

\step{A stationary mixing limit including the edges}
For clarity we derive the correlation formula for marked edges. Write
\[
 k_b(d)=\int_{-a/2}^{a/2}\frac{\ee(dt)}{(1+\ee(t))^b}\dd t,
 \qquad b=0,1,2.
\]
Thus \(k_0=K_a\) at integer arguments. \par\Needspace{8\baselineskip}\noindent Take distinct first-step edges \(x_i\to y_i\) and distinct second-step edges \(v_j\to w_j\). Put \(C_{ij}=\one_{\{y_i=v_j\}}\). In the limit their joint inclusion probability is the determinant of the block matrix
\begin{equation}\label{edges}
 \begin{pmatrix}
 [k_1(y_i-x_k)]_{i,k} &[k_0(y_i-v_l)-C_{il}]_{i,l}\\
 [k_2(w_j-x_k)]_{j,k}&[k_1(w_j-v_l)]_{j,l}
 \end{pmatrix}.
\end{equation}

To prove the formula put \(b_s=U^*e_s\) for the coordinate vector \(e_s\), and let \(B_x\) be the matrix with columns \(b_{x_i}\), with like notation for the other lists. Write \(P,Q\) for two diagonal matrices of indeterminates. Add each variable to its corresponding edge weight. By uniqueness of the matching, the coefficient of the product of all the variables is the required probability. Applying Cauchy--Binet to \eqref{ring} and normalizing on the left and right by \(D_0^{-1}\), the generating determinant is
\[
 \det\left(I+
 \begin{bmatrix}D_0^{-1}B_x&B_v\end{bmatrix}
 \begin{pmatrix}P&PCQ\\0&Q\end{pmatrix}
 \begin{bmatrix}B_y^*\\ B_w^*D_0^{-1}\end{bmatrix}\right).
\]
The term \(PCQ\) records contacts at middle vertices. Both normalizations use \(D_0^{-1}\). Call the three factors \(A,M,B\). Sylvester's identity gives \(\det(I+AMB)=\det(I+MBA)\). In \(I+MBA\), subtract \(PC\) times the lower block row from the upper one. This clears \(PCQ\) in \(M\) and introduces \(-PC\) in the identity, giving
\[
 \det(I+MBA)=\det\!\left(I+\operatorname{diag}(P,Q)
 \left[BA-\begin{pmatrix}0&C\\0&0\end{pmatrix}\right]\right).
\]
By row multilinearity the coefficient of the product of all variables is the determinant of the bracketed matrix. Its off-diagonal blocks are \(B_y^*B_v-C\) and \(B_w^*D_0^{-2}B_x\).

Each contraction \(b_s^*D_0^{-b} b_t\) is a Riemann sum tending to \(k_b(s-t)\). The interval stays away from the pole at half frequency because \(a\le1/2\).

By inclusion--exclusion this defines all cylinder probabilities of the limiting edge process. Consistency and the local path constraints pass to the limit, as does stationarity. For any fixed number of separated clusters, all off-diagonal blocks between clusters tend to zero by the Riemann--Lebesgue lemma, with no remaining contact terms. The determinant factors in the limit. Inclusion--exclusion and approximation by cylinders give mixing of every finite order for the edge process.

\step{Erasing orientations}
At a site \(j\) allow the two routes
\[
 j\longrightarrow j\longrightarrow j+1,\qquad
 j\longrightarrow j+1\longrightarrow j+1 ,
\]
provided the other middle site in \(\{j,j+1\}\) is vacant. Call this event availability, and encode the middle site by \(j+s\), \(s=0,1\). The probability of the first route with that vacancy is positive. In fact, write
\[
 s_a=\frac{\sin(\pi a)}{\pi},\qquad h_a=\frac{\tan(\pi a/2)}{2\pi}.
\]
We have \(k_1(0)=k_1(1)=a/2\), \(k_2(1)=h_a\), \(k_1(-1)=s_a-a/2\) and \(k_2(0)=a/2-h_a\) by integrating or using \(k_b(n)+k_b(n+1)=k_{b-1}(n)\). Given the two required edges at \(j=0\), only the incoming edge \(1\to1\) can occupy the other middle site. Subtracting its joint inclusion gives
\begin{align*}
 p&=\frac{a^2}4+(1-a)h_a-
 \det\begin{pmatrix}a/2&s_a-a/2&a-1\\ a/2&a/2&s_a\\ h_a&a/2-h_a&a/2\end{pmatrix}\\
  &=h_a((1-a)^2-s_a^2)+\frac{a^2}2(1-a+s_a)>0.
\end{align*}
Here \(s_a<1-a\) follows from \(\sin(\pi(1-a))<\pi(1-a)\).

Give all sites independent uniform priorities \(V_j\) on \([0,1]\), independent of the paths, both on the ring and in the limit. Retain local minima \(V_j<\min(V_{j-1},V_{j+1})\), then check availability. The retained available pairs are disjoint. Swapping the two routes fixes the endpoints and preserves \eqref{ring}. It leaves every selection unchanged since priorities are fixed and retained pairs are disjoint. The two routes are therefore equally likely on availability. A site is selected and available with probability \(2p/3\).

Erase the two route edges and the middle occupancy on each selected pair. Let \(E\) be the erased starts. The priorities, \(E\), first edges starting outside \(E\) and second edges ending outside \(E+1\) generate \(\mathcal G_0\). Omit the availability of rejected neighbors, since a flip may change it. Adjoining independent priorities preserves mixing of every finite order by factorization on product cylinders. The retained environment inherits stationarity and this mixing property as a local shift-equivariant factor.

Conditional on \(\mathcal G_0\), the missing bits are independent fair bits. For fixed finite \(J\), on \(J\subset E\) the commuting flips at \(J\) preserve the finite-ring law. For a retained cylinder, fix its finitely many relevant priorities, pass to the limit on edge cylinders and integrate by bounded convergence. Ties have probability zero. A monotone class argument extends flip invariance to all retained events. Thus for every finite \(J\subset\Z\), bit vector \(u\) and \(A\in\mathcal G_0\),
\[
 \PP(A,J\subset E,s_J=u)=2^{-|J|}\PP(A,J\subset E).
\]
Countability gives the conditional assertion simultaneously for all \(J,u\).
\end{proof}

\medskip
{\small\noindent\textbf{Use of AI and formal verification.}
OpenAI ChatGPT helped develop proofs, test counterexamples, review the literature and write Lean and Python code. It drafted and revised the English text. Claude and Gemini also reviewed the arguments. Lean~4 checked formal versions of Theorems~A--F and supporting results. The Python scripts test finite cases and symbolic identities.\par}
\clearpage
\phantomsection\pdfbookmark[1]{References}{refs}

\bigskip\hrule height .35pt\medskip
{\small
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 60G55. Secondary 60G10, 37A25, 37A30.\par
\noindent\textbf{Keywords.} Sine process, factorial correlations, lattice sampling, determinantal point processes, ergodic averages.\par}
\end{document}